\documentclass[10pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}

\usepackage[margin=2.0cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,bm}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{booktabs,tabularx,array,makecell}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}
\usepackage{titlesec}
\usepackage{caption}

\titleformat{\section}{\large\bfseries}{\thesection.}{0.55em}{}
\titleformat{\subsection}{\normalsize\bfseries}{\thesubsection}{0.55em}{}
\titlespacing*{\section}{0pt}{12pt}{5pt}
\titlespacing*{\subsection}{0pt}{8pt}{4pt}

\renewenvironment{abstract}{%
  \par\vspace{2pt}\noindent\textbf{\normalsize Abstract}\par\vspace{2pt}\small\linespread{1.01}\selectfont\noindent\ignorespaces
}{\par\vspace{3pt}\normalsize\linespread{1.05}\selectfont}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}

\newcommand{\dd}{\mathrm{d}}
\newcommand{\ve}[1]{\bm{#1}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\title{\vspace{-1.15cm}\textbf{\Large Impulsive Internal Counter-Flow, Electrostatic Vorticity Inertia Deficit, and a Sharp Three-Multipole Criterion in $U(1)$-Gauged Scalar Fields}}

\author{%
  \textbf{Rongzhen Dai}\\[3pt]
  \small Independent Researcher, Yangzhou, Jiangsu, China\\
  \small E-mail: \href{mailto:dairongzhen3@gmail.com}{dairongzhen3@gmail.com}\\
  \small ORCID: \href{https://orcid.org/0009-0005-7165-0080}{0009-0005-7165-0080}
}

\date{December 26, 2026}

\begin{document}

\maketitle


\begin{abstract}
Consider a localized, spherically symmetric, self-bound charged object of independently calibrated total charge $Q$ and rest energy $E_0$ interrogated from rest by weak curl-free electric impulses. We determine which directly computable constitutive observables separate minimally coupled $(3+1)$-dimensional $U(1)$-gauged complex scalar wave fields from rigid charged bodies, electrostatic-Poisson truncations, passive local bound-polarization dielectrics, and isotropic classical relativistic charged fluids. Four structural theorems---unconditional impulse-induced internal counter-flow (driven by electrostatic self-screening $v'(r) > 0$), the electrostatic rotational-vorticity inertia deficit, a sharp three-multipole realizability criterion with universal pure-order pairwise realizability and a two-probe mixed reduction, and an isotropic charged-fluid wave-gradient inertia gap---are established for spherically symmetric nodeless stationary states without fixing the localized scalar potential $U(n)$ ($U(0)=0$). Static diagnostics span four sextic-potential benchmarks (ungauged B1, $\beta=0$; screened B2, B3a, B3b, $\beta = 0.0020211415$--$0.02$), complemented by mirror-free axisymmetric Peierls--Yee full-Maxwell PDE controls on B2--B3b, ungauged $O(h^2)$ nulling on B1, and the full dynamical suite on B3b.

Our central result couples truncated-moment realizability with independent $(Q,E_0)$ calibration and rigid-translation subtraction. Under instantaneous pure dipole ($L=1$), quadrupole ($L=2$), and octupole ($L=3$) harmonic impulses $\Phi_{\mathrm{ext}}^{(L)} = -(\kappa_L/L)\, r^L P_L(\cos\theta)$, the 3D Derrick identity ($E_0 > 2T$) and Cauchy--Schwarz ($Q^2 \le 2T R_1$) force $R_1 > Q^2/E_0$. Hence \textbf{any two} independent pure-order conjugate readouts from $\{(R_1,R_2),(R_1,R_3),(R_2,R_3)\}$ are always reproduced identically by a single thin-shell passive local dielectric ($0 < M_{\mathrm{free}} \le E_0$), whereas all three jointly are realizable within this class (locally isotropic $\dd\mu(r) \ge 0$, allowing thin shells) \textbf{if and only if} $\Phi \equiv R_2^2 - (R_1 - Q^2/E_0)R_3 \le 0$ (equivalently $\Delta_{\mathrm{norm}} \equiv \Phi/R_2^2 \le 0$, or $D \equiv R_2^2/[(R_1 - Q^2/E_0)R_3] \le 1$ for $R_1 > Q^2/E_0$). Violation ($\Phi > 0$) is state-dependent across smooth potentials (an explicit $C^\infty$ ungauged non-negative potential counterexample attains $D \approx 0.67656 \le 0.70169 < 0.7017$) yet holds strongly across all four sextic benchmarks (B1: $D=15.74465$; B2: $4.53994$; B3a: $2.52006$; B3b: $2.01799$; live PDE $2.01876$ grid $Q_h$ / $2.01816$ continuum $Q$ at $h=0.25$). Whenever $\Phi > 0$, pre-selecting $a \in ((R_2 - \sqrt{\Phi})/R_3,\, (R_2 + \sqrt{\Phi})/R_3)$ reduces the test to \textbf{two} probes---mixed dipole--octupole $R_{\mathrm{mix}}(a) = R_1 + a^2 R_3$ plus pure quadrupole $R_2$---via $\Psi_a \equiv 2a R_2 - (R_{\mathrm{mix}}(a) - Q^2/E_0) > 0$, matching exact three-probe tolerances at target-tuned optima ($a_{\mathrm{wc}}^*$ for Regimes~I/III; $a_{\mathrm{wc}}^{(2)}$ for Regime~II) and giving four-benchmark guarantees of \textbf{$\pm 6.50\%$} (nominal $\varepsilon_1$), \textbf{$\pm 4.66\%$} (two-model readouts, exact $Q,E_0$, $\delta_2$), and \textbf{$\pm 3.25\%$} (two-model all inputs, $\delta_3 = \varepsilon_1/[1 + \sqrt{1 - \varepsilon_1^2}]$) at shared exact $a = 0.00962$. Because ungauged B1 also violates $\Phi \le 0$, Level 3 tests passive local dielectrics without isolating $\beta > 0$ self-screening (Level 1 separates $\beta > 0$ from $\beta = 0$ directly). Under the nonnegative raised-cosine pulse $f(t)=[1-\cos(2\pi t/\tau)]/\tau$---whose end-of-pulse velocity response kernel changes sign---with unrestricted passive oscillator spectra, rate-based exclusion breaks down at finite $\tau > 0$ (continuous endpoint $D=9/4$; fixed 3-shell $\times$ 4-frequency medium fitting all nine unrounded archived Table~\ref{tab:multipole6a} rates to $6.66\times 10^{-15}$--$8.94\times 10^{-15}$, or $1.16\times 10^{-6}$ vs.\ printed cells). By contrast, $\Phi \le 0$ is preserved on lossless linear oscillators under a truncated linear ramp $f(t)=2t/\tau^2$ strictly for continuous driving with exact $t=\tau^+$ velocity readout (delayed difference quotients reintroduce sign changes, giving $D=1 \to 2.25$ on one fixed medium), or under properly normalized total pulse work $\widetilde{R}_L = 2L W_L/\kappa_L^2$.

Three complementary diagnostics complete the hierarchy: (i) unconditional Chebyshev covariance counter-flow ($\dd H_+/\dd t(0^+)/\kappa > 0$, $\dd M_{1,\alpha}/\dd t(0^+)/\kappa < 0$ for $\alpha > 0$, without amplitude monotonicity), matching 5-component $O(h^2)$ extrapolated PDE rates on B3b to $0.0033\%$--$0.1297\%$ (B1 nulling to $0.0111\%$); (ii) the electrostatic-Poisson ($\ve{B}\equiv 0$) inertia deficit combining Poynting loss $(4/3)C/E_0 = 32.57\%$ with rotational-vorticity deficit $\Delta_{\mathrm{curl}}/E_0 = 0.3647\%$ ($M_{\mathrm{Poisson}}^{\mathrm{exact}}/E_0 = 0.6706$ on B3b), contrasted with non-circular $T=24$ full-Maxwell momentum partitioning ($65.86\%$ matter / $33.96\%$ Poynting over $[12,24]$; $0.23\%$ max deviation from $\kappa Q_h$, $\approx 0.098\%$ drift from $t=0^+$), $-49.30$ boundary Maxwell tension at $R=22.0$, and the $+18.117\%\,W_{\mathrm{ext}}$ Poisson electrostatic-rearrangement remainder; and (iii) the $6.10\%$ Bohm wave-gradient inertia gap $(2/3)G = 108.53$ separating B3b from any isotropic relativistic perfect fluid sharing $\beta$, $\rho_0(r)$, and pointwise instantaneous current matching.
\end{abstract}

\noindent\rule{\textwidth}{0.4pt}

\section{Introduction: Operational Setup and Constitutive Exclusion Hierarchy}
\label{sec:intro}

\subsection{Why Any Two Pure-Order Probes Fail, and When Three Pure-Order or Two Pre-Tuned Mixed Probes Succeed}
\label{sec:intro_setup}

Suppose an observer is presented with a localized, spherically symmetric, self-bound charged object at rest whose total electric charge $Q$ and total rest energy $E_0$ have been calibrated independently (via an independent static total-energy measurement or model rest-energy integral for $E_0$, and asymptotic Gauss flux for $\beta > 0$---or normalized external test-field coupling for the global $U(1)$ Noether charge when $\beta = 0$---so that steady-translation inertia $P/V$ tested in Section~\ref{sec:level2} remains strictly independent of $E_0$ calibration). To probe its internal constitutive law---specifically, whether its charge is carried by a rigid body, an electrostatic-only condensate, a rigid carrier embedded in a passive local polarizable medium, an isotropic classical relativistic charged fluid, or a minimally coupled complex scalar wave field---the observer prepares identical spherically symmetric nodeless stationary states and applies weak, curl-free harmonic electric impulses at $t = 0$:
\begin{equation}
  \Phi_{\mathrm{ext}}^{(L)}(r,\theta) = -\frac{\kappa_L}{L}\, r^L P_L(\cos\theta), \qquad L \in \{1,2,3\},
\end{equation}
where $P_L$ is the Legendre polynomial ($L=1$ uniform dipole field, $L=2$ quadrupole field, $L=3$ octupole field), $\kappa_L$ is the weak impulse amplitude, and $\ve{E}_{\mathrm{ext}}^{(L)}(t,\ve{x}) = -\nabla\Phi_{\mathrm{ext}}^{(L)}(\ve{x})\,\delta(t)$. Immediately after each impulse ($t = 0^+$), the observer reads out the laboratory-frame conjugate multipole response rate:
\begin{equation}
  R_L \equiv \frac{1}{\kappa_L} \left.\frac{\dd}{\dd t} \int r^L P_L(\cos\theta)\, \rho(t,\ve{x})\,\dd^3 x\right|_{t=0^+}.
\end{equation}

Why is \textbf{no pair} of independent pure-order readouts from $\{R_1, R_2, R_3\}$ sufficient to exclude an ordinary passive local dielectric? Under a uniform dipole impulse ($L=1$), a rigid collective carrier of charge $Q$ and mass $0 < M_{\mathrm{free}} \le E_0$ accelerates as a whole and contributes $Q^2/M_{\mathrm{free}} \ge Q^2/E_0$ to $R_1$, while any passive local bound polarizability measure $\dd\mu(r) = 4\pi r^2 \alpha_P(r)\,\dd r \ge 0$ adds $m_0 = \int \dd\mu$. For $L=2$ and $L=3$, spherical symmetry zeroes out both net force and net torque on the rigid carrier, leaving $R_2 = \int r^2\,\dd\mu$ and $R_3 = \int r^4\,\dd\mu$. Because the 3D Derrick identity ($E_0 > 2T$) and Cauchy--Schwarz ($Q^2 \le 2T R_1$) force $R_1 - Q^2/E_0 > 0$ unconditionally for every localized stationary scalar state (Section~\ref{sec:level3_theorems}, Proposition~\ref{prop:pairwise}), a single thin polarizable shell at an appropriately chosen radius $r_0$ combined with a rigid carrier $M_{\mathrm{free}} \in (0, E_0]$ can always reproduce \textbf{any chosen pair}---$(R_1,R_2)$, $(R_1,R_3)$, or $(R_2,R_3)$---identically.

When all three pure-order probes $(R_1, R_2, R_3)$ are evaluated jointly, however, Cauchy--Schwarz on $\dd\mu \ge 0$ enforces $R_2^2 \le m_0 R_3 \le (R_1 - Q^2/E_0)R_3$, yielding the sign-safe polynomial realizability condition:
\begin{equation}
  \Phi(R_1, R_2, R_3, Q, E_0) \equiv R_2^2 - \left(R_1 - \frac{Q^2}{E_0}\right) R_3 \le 0
\end{equation}
(equivalently $D \equiv R_2^2 / [(R_1 - Q^2/E_0)R_3] \le 1$ whenever $R_1 > Q^2/E_0$). As proved in Section~\ref{sec:level3_theorems}, when thin spherical shells are permitted, $\Phi \le 0$ (for $R_2, R_3 > 0$) is both \textbf{necessary and sufficient} for joint realizability: any positive triple satisfying $\Phi \le 0$ is realized exactly by a single thin shell at $r_0 = \sqrt{R_3/R_2}$ paired with rigid carrier mass $M_{\mathrm{free}} = Q^2/(R_1 - R_2^2/R_3) \in (0, E_0]$. Whether a given scalar equilibrium violates $\Phi \le 0$ is state-dependent and must be tested per benchmark (an explicit $C^\infty$ ungauged non-negative potential counterexample in Section~\ref{sec:level3_theorems} attains $D \approx 0.67656$ with analytic upper bound $D < 0.7017$, whereas all four sextic-potential benchmarks in Table~\ref{tab:multipole6a} satisfy $\Phi > 0$ strongly). Moreover, whenever $\Phi > 0$, if a mixed dipole--octupole superposition is permitted with a pre-selected mixing coefficient $a > 0$, Corollary~\ref{cor:mixed} (Section~\ref{sec:level3_theorems}) proves that \textbf{two} impulses ($R_{\mathrm{mix}}(a) = R_1 + a^2 R_3$ and $R_2$) suffice and can match the exact worst-case error tolerance of the three-probe pure-order protocol when $a$ is chosen for the target scale, while the three pure-order readouts retain the advantage of being completely scale-free without requiring prior choice of $a$. Throughout this work, all quantities are formulated as directly computable model observables in natural dimensionless units ($c = 1$, bare scalar mass $m = 1$), distinguishing theoretical constitutive diagnostics from existing laboratory readouts, and separating one-sided nominal criterion-sign tolerances from two-model measurement-overlap guarantees (Section~\ref{sec:level3_benchmarks}).

\subsection{Relation to Prior Literature}
\label{sec:intro_lit}

Nontopological solitons stabilized by a conserved $U(1)$ Noether charge $Q$ in $(3+1)$-dimensional Klein--Gordon--Maxwell (KGM) theory---gauged Q-balls---have been reviewed by Nugaev and Shkerin~\cite{Nugaev2020} and Zhou~\cite{Zhou2025}. Four lines of prior work frame our constitutive inverse analysis:

\begin{itemize}[leftmargin=1.4em,itemsep=3pt]
  \item \textbf{Equilibrium self-screening and variational structure.} Lee et al.~\cite{Lee1989} established that Coulomb self-repulsion depresses the interior effective phase frequency relative to the asymptotic frequency $\Omega$ and caps equilibrium charge. Variational existence, $\dd E/\dd Q = \omega$, and global-to-gauged mappings were developed by Gulamov, Nugaev, and Smolyakov~\cite{Gulamov2014}, Loginov and Gauzshtein~\cite{Loginov2020}, Heeck et al.~\cite{Heeck2021a}, Heeck, Rajaraman, and Verhaaren~\cite{Heeck2021b}, and Almumin~\cite{Almumin2024}. For sixth-order (sextic) scalar potentials, Han and Su~\cite{Han2023} proved existence of positive radial stationary solutions together with strict radial monotonicity of the local gauge-invariant frequency $v'(r) > 0$ (their Lemma~5.2).

  \item \textbf{Stability criteria and nonlinear time evolution.} Panin and Smolyakov~\cite{Panin2017} showed that the global Q-ball slope condition $\dd Q/\dd\omega < 0$ does not yield a general classical stability criterion once $U(1)$ gauge coupling is turned on. Stress stability, thin-wall angular instability bounds, spectral diagnostics, and axisymmetric/3D evolutions were investigated by Loiko and Shnir~\cite{Loiko2022}, Rajaraman~\cite{Rajaraman2025}, Chen, Andersson, and Li~\cite{Chen2026}, Kinach and Choptuik~\cite{Kinach2023}, Kinach and Choptuik~\cite{Kinach2024a}, and Kinach and Choptuik~\cite{Kinach2024b}.

  \item \textbf{External-field collective motion and electromagnetic inertia.} Long and Stuart~\cite{Long2009} proved modulation stability and derived the effective relativistic Lorentz force law for collective coordinates in the weak-coupling, slowly varying external-field limit (their Theorem~12), while Panin and Smolyakov~\cite{Panin2019} examined ungauged Q-balls in external scalar potentials. In classical Maxwell electrodynamics, Lorentz-boosting a rest-frame spherical electric field shows that a translating spherical charge carries Abraham--Lorentz--Poincar\'e Poynting momentum $(4/3)C\ve{V}$, whereas electrostatic-Poisson truncations ($\ve{B} \equiv 0$; e.g., Satarov, Mishustin, and St\"ocker~\cite{Satarov2022}) break boost covariance. Here we extend these analyses to strong electrostatic screening under impulsive fields, uncovering both comoving internal counter-flow and an extra rotational-vorticity inertia deficit $\Delta_{\mathrm{curl}} > 0$ beyond $(4/3)C$.

  \item \textbf{Truncated moment theory, electromagnetic passivity bounds, multipole sum rules, and inverse non-uniqueness.} Mathematically, the existence and atomic (finitely supported) representation of positive measures matching a truncated moment sequence $(m_0, m_1, m_2)$ are classical results of truncated moment theory (Curto and Fialkow~\cite{Curto1991}). In macroscopic and single-particle electromagnetism, microcausality and absorption positivity yield dispersion-relation positivity bounds on static response parameters $\varepsilon(0,0) - 1$ and $\varepsilon(0,0) - 1/\mu(0,0)$ (Creminelli et al.~\cite{Creminelli2024}), while Cauer representations of positive-real functions and associated sum rules establish rigorous time-domain constraints on passive dielectric responses, including effects of finite pulse rise times (Nordebo and \v{S}tumpf~\cite{Nordebo2024}); both frameworks constrain single-channel susceptibilities rather than cross-order multipole realizability cones with rigid-translation subtraction. In nuclear density-functional theory, energy-weighted sum rules also exhibit the $\int \rho |\nabla F|^2\,\dd^3 x$ moment structure yielding $4\pi L r^{2L-2}$ radial weights for solid spherical harmonics $r^L P_L$ (Hinohara~\cite{Hinohara2019}, Eq.~(59)). Effective dielectric soliton couplings were analyzed by Gudnason~\cite{Gudnason2020}, and Rentzber~\cite{Rentzber2026} demonstrated that distinct conserved currents can share an identical charge-density history. Our physical contribution is not a new abstract moment theorem or single-susceptibility passivity bound, but rather coupling this truncated-moment realizability boundary with independent $(Q,E_0)$ calibration, rigid-translation subtraction $m_0 \le R_1 - Q^2/E_0$, and explicit one-sided versus two-model error margins to produce a testable physical exclusion criterion against the specified class of passive local dielectrics---a state-dependent criterion cleanly violated across all four sextic-potential benchmarks (both ungauged and gauged)---while establishing universal pure-order pairwise realizability, the target-tuned two-probe mixed-multipole reduction, and the sign-changing velocity-kernel finite-pulse breakdown.
\end{itemize}

Table~\ref{tab:hierarchy} summarizes the four-level constitutive diagnostic hierarchy established in Sections~\ref{sec:level1}--\ref{sec:level4} and its verified scope boundaries.

\begin{table}[htbp]
\centering
\caption{Four-Level Constitutive Diagnostic Hierarchy and Verified Scope Boundaries.}
\label{tab:hierarchy}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabularx}{\textwidth}{@{}L{1.45cm}L{3.0cm}YY@{}}
\toprule
\textbf{Level} & \textbf{Competing Model Class Tested} & \textbf{Core Quantitative Criterion} & \textbf{Verified Scope \& Explicit Boundaries} \\
\midrule
\textbf{Level 1} (Sec.~\ref{sec:level1}) &
Point charge, rigid charged sphere, ungauged condensate ($\beta = 0$) &
Unconditional Chebyshev covariance theorem (no monotonicity needed on $u(r)$): weak axial impulse $\kappa$ produces comoving $\dd H_+/\dd t(0^+)/\kappa > 0$ and $\dd M_{1,\alpha}/\dd t(0^+)/\kappa < 0$ ($\alpha > 0$); 5-component 2D full-Maxwell $O(h^2)$ extrapolation match to $0.0033\%$--$0.1297\%$ vs.\ static quadrature on B3b; ungauged B1 nulls to $0.0111\%$. &
Diagnoses internal electrostatic self-screening ($\beta > 0$) and eliminates point, rigid, and ungauged carriers. Single-snapshot $L=1$ summary dipole/hemisphere rates do not yet exclude inhomogeneous polarizable spheres (Section~\ref{sec:composite_ce}, though full spatial profiles differ). \\
\addlinespace[4pt]
\textbf{Level 2} (Sec.~\ref{sec:level2}) &
Pure electrostatic-Poisson truncation ($\ve{A}\equiv 0$, $\ve{B}\equiv 0$) &
Self-screening $\nabla\times(v(r)\hat{\ve{e}}_z) \neq 0$ produces a strictly positive rotational-vorticity deficit $\Delta_{\mathrm{curl}} > 0$ beyond the missing $(4/3)C$ Poynting inertia ($M_{\mathrm{Poisson}}^{\mathrm{exact}}/E_0 = 0.6706$ on B3b: $32.57\%$ Poynting $+ 0.3647\%$ vorticity deficit); non-circular $T=24$ full-Maxwell budget on B3b confirms $65.86\%$ matter $+ 33.96\%$ Poynting momentum. &
Eliminates $\ve{B}\equiv 0$ truncations on screened states (vanishes on B1). Multi-radius flux across $R\in\{18,21,25\}$ is finite-sphere net transport, and finite-sphere core diagnostics are not Lorentz invariants due to boundary Maxwell tension ($-49.30$ at $R=22.0$). On the Poisson track, $\ve{B}\equiv 0$ zeroes only Poynting flux, leaving a $+18.117\%\,W_{\mathrm{ext}}$ electrostatic-rearrangement remainder outside scalar $+$ Poynting flux. \\
\addlinespace[4pt]
\textbf{Level 3} (Sec.~\ref{sec:level3}) &
Rigid spherical collective carrier ($0 < M_{\mathrm{free}} \le E_0$) + locally isotropic non-negative instantaneous polarizability measure $\dd\mu(r)\ge 0$ &
\textbf{Sharp iff instantaneous realizability criterion} $\Phi \equiv R_2^2 - (R_1 - Q^2/E_0)R_3 \le 0$ (sign-safe $\Delta_{\mathrm{norm}} = \Phi/R_2^2 \le 0$); \textbf{universal pure-order pairwise realizability} (Proposition~\ref{prop:pairwise}); \textbf{two-probe mixed reduction} $\Psi_a > 0$ (Corollary~\ref{cor:mixed}) matching exact 3-probe tolerances at target-tuned optima and giving four-benchmark guarantees at shared exact $a=0.00962$: \textbf{$\pm 6.50\%$} (nominal), \textbf{$\pm 4.66\%$} (two-model readouts, exact $Q,E_0$), \textbf{$\pm 3.25\%$} (two-model all four inputs). Violated across \textbf{all four sextic benchmarks}: B1 ($D=15.74465$), B2 ($4.53994$), B3a ($2.52006$), B3b ($2.01799$; PDE $2.01876$ at $h=0.25$). &
Necessary and sufficient (allowing thin shells) in the $\tau\to 0^+$ limit. Violation ($\Phi > 0$) is state-dependent across smooth scalar potentials (Section~\ref{sec:level3_theorems} constructs an explicit $C^\infty$ ungauged non-negative potential with $D\approx 0.67656 \le 0.70169 < 0.7017$). Two-probe mixed test requires pre-selecting $a\in((R_2-\sqrt{\Phi})/R_3,(R_2+\sqrt{\Phi})/R_3)$. Regime~III is tighter than Regimes~I and~II; Regimes~I and~II are not universally ordered (strictly interior B2 $\pm 5\%$ overlap at $a=0.00962$). Ungauged B1 also violates $\Phi\le 0$ (Level 1 alone separates $\beta>0$ from $\beta=0$). Under the nonnegative raised-cosine pulse (whose end-of-pulse velocity kernel changes sign) and unrestricted oscillator spectra, continuous endpoint readout reaches $D=9/4$ and one fixed 3-shell $\times$ 4-frequency medium fits all 9 unrounded archived Table~\ref{tab:multipole6a} rates to $6.66\times 10^{-15}$--$8.94\times 10^{-15}$ ($1.16\times 10^{-6}$ vs.\ printed cells). On lossless linear oscillators, $\Phi\le 0$ survives a linear ramp $f(t)=2t/\tau^2$ strictly under continuous driving with exact $t=\tau^+$ velocity readout (delayed difference quotients give $D=1\to 2.25$ on one fixed medium), or under normalized total work $\widetilde{R}_L = 2LW_L/\kappa_L^2$; nonlocal kernels and deformable continua lie outside Theorem~\ref{thm:multipole}. \\
\addlinespace[4pt]
\textbf{Level 4} (Sec.~\ref{sec:level4}) &
Isotropic classical relativistic charged fluid ($p_r = p_t$) with identical $\beta$, $\rho_0(r)$, and pointwise $t=0^+$ current matching &
Matching both $\rho_0(r) = u^2 v$ and $\ve{j}(0^+) = u^2 \ve{E}_{\mathrm{impulse}}$ locks fluid + EM rest energy and drift mass at $2T + (4/3)C = 1671.49$ on B3b, missing the $6.10\%$ Bohm wave-gradient inertia $(2/3)G = 108.53$; discrete gauge phase--flux consistency on B3b holds to $10^{-12}$--$10^{-11}$ on core plaquettes. &
Eliminates isotropic perfect fluids sharing $\rho_0(r)$ and pointwise current kernel without extra supporting stress. Independent knowledge of $\rho_0(r)$ is essential (rescaling counterexample in Section~\ref{sec:fluid_gap}). \\
\bottomrule
\end{tabularx}
\end{table}

\section{Potential-Independent Identities, Stationary Benchmarks, and Large-Box Spectral Audit}
\label{sec:foundation}

\subsection{Governing Klein--Gordon--Maxwell System and Potential-Independent Laws}
\label{sec:kgm}

In $(3+1)$-dimensional Minkowski spacetime with signature $(+,-,-,-)$ and natural dimensionless units ($c=1$, bare scalar mass $m=1$), a complex scalar field $\psi(t,\ve{x})$ minimally coupled to an Abelian $U(1)$ gauge potential $A_\mu = (A_0, \ve{A})$ with coupling $\beta \ge 0$ ($\beta = e^2$) and general smooth localized self-binding potential $U(n)$ satisfying $U(0)=0$ ($n = |\psi|^2$) obeys the Lagrangian:
\begin{equation}
  \mathcal{L} = \frac{1}{2}|D_t\psi|^2 - \frac{1}{2}|D_{\ve{x}}\psi|^2 - U(|\psi|^2) - \frac{1}{4\beta}F_{\mu\nu}F^{\mu\nu},
\end{equation}
with covariant derivatives $D_t\psi = (\partial_t + i A_0)\psi$ and $D_{\ve{x}}\psi = (\nabla - i\ve{A})\psi$, conjugate momentum $\pi = D_t\psi$, Noether charge density $\rho = -\operatorname{Im}(\psi^*\pi)$, and spatial current $\ve{j} = \operatorname{Im}(\psi^* D_{\ve{x}}\psi)$. External curl-free electric impulses $\ve{E}_{\mathrm{ext}}(t,\ve{x}) = \partial_t\ve{A}_{\mathrm{ext}}(t,\ve{x})$ enter gauge-invariantly via $\ve{A} \to \ve{A} - \ve{A}_{\mathrm{ext}}$. (For the ungauged control $\beta = 0$, the self-field Maxwell action term is omitted---setting $A_0 \equiv 0$, $C = 0$, and $v(r) \equiv \Omega$---while retaining the external test-field coupling $\ve{A}_{\mathrm{ext}}$.) Coupled to full relativistic Maxwell dynamics (Track~B):
\begin{equation}
  D_t^2\psi - D_{\ve{x}}^2\psi + 2U'(|\psi|^2)\psi = 0, \qquad
  \nabla\cdot\ve{E} = \beta\rho, \quad
  \partial_t\ve{E} = \nabla\times\ve{B} - \beta\ve{j}, \quad
  \partial_t\ve{B} = -\nabla\times\ve{E}.
\end{equation}
In the electrostatic-Poisson truncation (Track~A), spatial gauge potentials and magnetic fields are suppressed ($\ve{A}\equiv 0$, $\ve{B}\equiv 0$) while $-\nabla^2 A_0 = \beta\rho$ is solved instantaneously on each time slice.

For any spherically symmetric nodeless stationary state $\psi_0(t,\ve{x}) = u(r)\exp(-i\Omega t)$, $A_0(\ve{x}) = \phi_0(r)$, $\ve{A}(\ve{x})=0$, define the local gauge-invariant phase frequency $v(r) = \Omega - \phi_0(r)$. Three foundational identities hold \textbf{independently of the specific functional form of $U(n)$}:
\begin{enumerate}[leftmargin=1.5em,itemsep=3pt]
  \item \textbf{Universal electrostatic self-screening:} Whenever $\beta > 0$ and $u(r)\not\equiv 0$ with $v(r) > 0$, radial integration of $v'' + (2/r)v' = \beta u^2 v$ yields:
  \begin{equation}
    v'(r) = \frac{\beta}{r^2}\int_0^r s^2 u(s)^2 v(s)\,\dd s > 0 \quad \text{for all } r > 0, \qquad 0 < v(0) < v(r) < \Omega.
  \end{equation}
  Electrostatic repulsion typically creates a central amplitude dip $u(0) < u_{\max}$; none of our theorems assume $u'(r) \le 0$.

  \item \textbf{Three-dimensional Derrick energy--inertia partition:} Defining $Q = \int u^2 v\,\dd^3 x$, $A = \int u^2\,\dd^3 x$, $\bar{v} = Q/A$, gradient energy $G = \frac{1}{2}\int |\nabla u|^2\,\dd^3 x$, potential energy $P = \int U(u^2)\,\dd^3 x$, phase-kinetic energy $T = \frac{1}{2}\int u^2 v^2\,\dd^3 x$, Coulomb energy $C = \frac{1}{2\beta}\int |\nabla v|^2\,\dd^3 x$, and total rest energy $E_0 = G + P + T + C$, spatial rescaling $\ve{x}\to\lambda\ve{x}$ at fixed $(u,v)$ gives the exact virial identity $G + 3P - 3T - C = 0$. Eliminating $P$ yields:
  \begin{equation}
    E_0 = 2T + \frac{2}{3}G + \frac{4}{3}C,
  \end{equation}
  partitioning total rest mass into phase-flow inertia $2T$, scalar wave-gradient (Bohm stress) inertia $(2/3)G$, and classical Abraham--Lorentz--Poincar\'e electromagnetic inertia $(4/3)C$.

  \item \textbf{Anisotropic wave-gradient stress:} Multiplying $u'' + (2/r)u' + v^2 u - 2u U'(u^2) = 0$ by $u'$ shows that the radial and tangential pressures of the condensate differ by $p_r(r) - p_t(r) = [u'(r)]^2 > 0$ wherever $u'(r)\neq 0$, directly sourcing the $(2/3)G$ inertia contribution.
\end{enumerate}

\subsection{Four Spherically Symmetric Nodeless Stationary Benchmarks}
\label{sec:benchmarks}

For quantitative benchmarking we adopt the standard sextic scalar potential $U(n) = \frac{1}{2}n - \frac{1}{2}n^2 + \frac{1}{6}n^3$ (so $2U'(n) = (1-n)^2$). Tables~\ref{tab:benchmarks2a} and~\ref{tab:benchmarks2b} list four spherically symmetric nodeless stationary states solved on $N=1280$ radial intervals with exact exterior Coulomb matching: B1 (ungauged control matching $Q$ of B2), B2 (weakly screened core), B3a (moderately screened core), and B3b (deeply screened core where $(4/3)C/E_0 = 32.57\%$ and $(2/3)G/E_0 = 6.10\%$). The three screened gauged benchmarks (B2, B3a, B3b) were also cross-checked with the archived adaptive boundary-value solver (600 initial nodes, 2401-point trapezoidal quadrature) used to initialize the 2D PDE benchmarks in Section~\ref{sec:level3} (multipole and multi-radius PDE dataset in Table~\ref{tab:archive}), agreeing with the $N=1280$ profiles to five significant figures across all printed multipole and energy diagnostics.

\begin{table}[htbp]
\centering
\renewcommand{\thetable}{2A}
\renewcommand{\theHtable}{2A}
\caption{Spherically Symmetric Nodeless Stationary Benchmarks: Core Equilibrium Parameters ($N=1280$ Radial Profiles, Dimensionless Model Units).}
\label{tab:benchmarks2a}
\footnotesize
\setlength{\tabcolsep}{7pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
\textbf{Benchmark} & $\bm{\beta}$ & $\bm{\Omega}$ & $\bm{Q}$ & $\bm{A}$ & $\bm{E_0}$ & $\bm{R_{\mathrm{rms}}}$ & \textbf{3D Virial Rel.\ Err.} \\
\midrule
\textbf{B1}  & 0.0000000    & 0.5600000 & 9826.3323 & 17547.0220 & 5806.0795 & 10.9090 & 4.70e-15 \\
\textbf{B2}  & 0.0020211415 & 0.6696870 & 9826.3323 & 18263.7197 & 6459.4749 & 11.2028 & 2.12e-14 \\
\textbf{B3a} & 0.0080000    & 0.8405683 & 4800.0000 & 9131.2503  & 3730.0223 & 9.1055  & 1.03e-14 \\
\textbf{B3b} & 0.0200000    & 0.9700249 & 2022.0000 & 3782.1741  & 1780.0211 & 6.9793  & 6.04e-15 \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[htbp]
\centering
\renewcommand{\thetable}{2B}
\renewcommand{\theHtable}{2B}
\caption{Spherically Symmetric Nodeless Stationary Benchmarks: Energy Partition and Electrostatic Screening Diagnostics.}
\label{tab:benchmarks2b}
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lrrrrcccc@{}}
\toprule
\textbf{Benchmark} & $\bm{G}$ & $\bm{P}$ & $\bm{T}$ & $\bm{C}$ & $\bm{u(0)/u_{\max}\ (r_{\max})}$ & $\bm{v(0)/\bar{v}}$ & $\bm{\frac{4}{3}C/E_0}$ & $\bm{\frac{2}{3}G/E_0}$ \\
\midrule
\textbf{B1}  & 455.0000 & 2599.7064 & 2751.3731 & 0.0000   & 1.24900 / 1.24900 (0.00)  & 0.5600 / 0.5600 & 0.00\%  & 5.22\% \\
\textbf{B2}  & 463.1479 & 2706.0433 & 2645.4970 & 644.7867 & 1.22716 / 1.23770 (10.56) & 0.5054 / 0.5380 & 13.31\% & 4.78\% \\
\textbf{B3a} & 292.6891 & 1419.9692 & 1267.6163 & 749.7477 & 1.20534 / 1.22670 (8.19)  & 0.4508 / 0.5257 & 26.80\% & 5.23\% \\
\textbf{B3b} & 162.7937 & 636.5322  & 545.8475  & 434.8476 & 1.19827 / 1.21859 (5.48)  & 0.4309 / 0.5346 & \textbf{32.57\%} & \textbf{6.10\%} \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Fixed-Step Large-Box Linearized Spectral Audit and Energetic Non-Minimality Note}
\label{sec:spectral}

Because $\dd Q/\dd\omega < 0$ does not guarantee classical stability for gauged Q-balls (Panin and Smolyakov~\cite{Panin2017}), we audit the linearized fixed-charge angular Schur-complement operator $H_l = -\dd^2/\dd r^2 + l(l+1)/r^2 + [1 - 6u^2 + 5u^4 - v^2] + 4\beta uv(-\Delta_l + \beta u^2)^{-1}(uv)$ on our primary live-PDE benchmark \textbf{B3b} at fixed radial step $h = 0.10$ while expanding the box radius $R_{\max} = 40 \to 80 \to 120$ (Table~\ref{tab:spectral}) (probing finite-box-length sensitivity at fixed grid spacing). The true full-space continuum threshold sits at $1 - \Omega^2 = 0.05905$, whereas the slowly decaying $1/r$ Coulomb tail keeps the box-edge potential $1 - v(R_{\max})^2$ elevated above $0.05905$ on moderate boxes.

\begin{table}[htbp]
\centering
\renewcommand{\thetable}{3}
\renewcommand{\theHtable}{3}
\caption{Fixed-Step Large-Box Angular Spectral Scaling on B3b ($h=0.10$, $R_{\max} = 40 \to 80 \to 120$).}
\label{tab:spectral}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}rcccccc@{}}
\toprule
\makecell{\textbf{Box Radius}\\$\bm{R_{\max}}$} &
\makecell{\textbf{True Continuum}\\$\bm{1-\Omega^2}$} &
\makecell{\textbf{Box-Edge Potential}\\$\bm{1-v(R_{\max}-0.10)^2}$\textbf{*}} &
\makecell{$\bm{l=1}$ \textbf{Translation}\\\textbf{Zero Mode}} &
\makecell{$\bm{l=1}$ \textbf{Second}\\\textbf{(Box Continuum)}} &
\makecell{$\bm{l=2}$ \textbf{Lowest}\\\textbf{Bound Mode} $\bm{\lambda_2}$} &
\makecell{$\bm{l=2}$ \textbf{Second}\\\textbf{(Box Continuum)}} \\
\midrule
\textbf{40.0}  & 0.05905 & 0.20902 & $-0.00045$ & 0.27768 & \textbf{+0.01328} & 0.28183 \\
\textbf{80.0}  & 0.05905 & 0.13557 & $-0.00045$ & 0.16219 & \textbf{+0.01328} & 0.16312 \\
\textbf{120.0} & 0.05905 & 0.11040 & $-0.00045$ & 0.12568 & \textbf{+0.01328} & 0.12607 \\
\bottomrule
\end{tabular}%
}
\par\vspace{3pt}
\begin{minipage}{\textwidth}
\scriptsize\textit{*Note: Box-edge potential values are evaluated at the last interior grid node $R_{\max}-0.10$; the corresponding true-boundary values at $r = R_{\max}$ are $0.20866$, $0.13547$, and $0.11036$.}
\end{minipage}
\end{table}

The lowest quadrupole eigenvalue $\lambda_2 = +0.01328$ lies strictly below $1-\Omega^2 = 0.05905$ and remains invariant to five decimal places across $R_{\max}=40$--$120$ (showing no negative eigenvalue other than the discretization-shifted $l=1$ translation zero mode across the audited $l=1,2$ fixed-charge angular operators, qualitatively consistent with Rajaraman~\cite{Rajaraman2025}; fixed-step $h=0.10$ box expansion tests box-length sensitivity and does not constitute a full-space nonlinear dynamical stability proof or exhaust higher-$l$ sectors), whereas the second $l=1$ and $l=2$ eigenvalues track $1-v(R_{\max})^2$ downward toward the continuum. Across all four benchmarks on $R_{\max}=40$--$45$ ($N=320\to 640\to 1280$), the $l=1$ translation zero mode converges at second order (order $2.00$) to $\le 5.54\times 10^{-5}$ ($5.531\times 10^{-5}$ on B3b), confirming the numerical quality of the stationary backgrounds used for impulsive probing.

\medskip
\noindent\textbf{Explicit distinction from global ground states.} Benchmarks \textbf{B3a} and \textbf{B3b} are strictly \textbf{not} global fixed-charge energy minimizers (analogous to classical charged drops; Bohr and Wheeler~\cite{Bohr1939}): direct half-charge solutions and charge-conserving separated-support trial configurations (individual ball radius $29$ with non-overlapping matter supports and combined Gauss electric field) confirm that two separated equal-charge nodeless spheres of charge $Q/2$ have strictly lower total energy than the single core even at finite center-to-center separation including mutual Coulomb repulsion $\beta(Q/2)^2/(4\pi D_{\mathrm{sep}})$: on \textbf{B3a} ($Q/2=2400$, $\Omega_{\mathrm{half}}=0.7667668$), $2E_{\mathrm{half}}=3599.97$ versus $E_0=3730.02$ (remaining lower by $68.93$--$93.38$ for $D_{\mathrm{sep}}=60$--$100$); on \textbf{B3b} ($Q/2=1011$, $\Omega_{\mathrm{half}}=0.8675142$), $2E_{\mathrm{half}}=1700.52$ versus $E_0=1780.02$ (remaining lower by $52.39$--$63.23$ for $D_{\mathrm{sep}}=60$--$100$). On \textbf{B2} ($Q/2=4913.1662$, $\Omega_{\mathrm{half}}=0.6458447$), two asymptotically separated half-charge spheres yield $2E_{\mathrm{half}} - E_0 \approx -3.10\times 10^{-6}$ (agreeing with $E_0=6459.4749$ to four decimal places, without a rigorous analytical proof certifying exact equality to zero or global minimality). Accordingly, we refer to all four benchmarks uniformly as \textbf{spherically symmetric nodeless stationary states} (free of non-zero-mode negative eigenvalues in the audited $l=1,2$ angular sectors on B3b per Table~\ref{tab:spectral}), because Theorems~\ref{thm:counterflow}--\ref{thm:fluid} require only stationarity and (where noted) electrostatic self-screening, not global energy minimization.

\section{Level 1 Exclusion: Unconditional Covariance Counter-Flow and Sub-Grid PDE Closure}
\label{sec:level1}

\subsection{Impulse-Induced Internal Counter-Flow Without Amplitude Monotonicity}
\label{sec:counterflow}

Subjecting a spherically symmetric nodeless stationary core $(u(r),v(r))$ at $t=0$ to a weak uniform axial electric impulse $\ve{E}_{\mathrm{ext}}(t) = \kappa\delta(t)\hat{\ve{e}}_z$ ($A_{\mathrm{ext},z}(t) = \kappa\Theta(t)$) leaves the charge density continuous, $\rho(0^+,\ve{x}) = u(r)^2 v(r)$, while imprinting spatial current $j_z(0^+,\ve{x}) = \kappa u(r)^2$. The local axial charge-flow velocity is therefore $u_{\mathrm{flow},z}(r) = j_z(0^+)/\rho(0^+) = \kappa/v(r)$. Because electrostatic self-screening enforces $v'(r) > 0$ everywhere, the interior core accelerates faster than the outer shell while the charge centroid moves at $v_{\mathrm{cm}}(0^+) = \kappa A/Q = \kappa/\bar{v}$. Transforming to the comoving frame $z_c = z - z_{\mathrm{cm}}(t)$ yields $\partial_t\rho_c(0^+,\ve{x}) = \kappa\cos\theta\, f_1(r)$, with $f_1(r) = (1/\bar{v})(u^2 v)' - (u^2)'$.

\begin{theorem}[Unconditional Chebyshev Covariance Sign Theorem]
\label{thm:counterflow}
Let $(u(r),v(r))$ be any smooth, finite-energy spherically symmetric nodeless stationary state with $u(r)\not\equiv 0$, $v(r)>0$, strictly increasing local frequency $v(r)$ with $v'(r)>0$ for all $r>0$ (requiring no monotonicity assumption on $u(r)$), and convergent radial moments $\int_0^\infty r^{\alpha+2} u(r)^2 v(r)\,\dd r < \infty$. Define the normalized radial probability measure $\dd\mu(r) = (4\pi r^2 u(r)^2/A)\,\dd r$ (for which $\mathbb{E}_\mu[v]=\bar{v}$). Then:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item The comoving electric dipole rate vanishes identically by definition of the centroid: $\dd D_1/\dd t(0^+)/\kappa = (4\pi/3)\int_0^\infty r^3 f_1(r)\,\dd r \equiv 0$ (distinct from the nonvanishing laboratory-frame dipole rate $R_1 = A$ analyzed in Section~\ref{sec:level3}).
  \item The comoving front-half-space ($z_c > 0$) charge rearrangement rate $H_+(t) = \int_{z_c > 0}\rho\,\dd^3 x$ is strictly positive:
  \begin{equation}
    \frac{1}{\kappa}\frac{\dd H_+}{\dd t}(0^+) = \pi\int_0^\infty r^2 f_1(r)\,\dd r = -\frac{A}{2\bar{v}}\operatorname{Cov}_\mu\!\left(v,\frac{1}{r}\right) > 0.
  \end{equation}
  \item For every radial exponent $\alpha > 0$, the comoving radial-weighted dipole $M_{1,\alpha}(t) = \int r_c^\alpha z_c\rho\,\dd^3 x$ has strictly negative initial rate:
  \begin{equation}
    \frac{1}{\kappa}\frac{\dd M_{1,\alpha}}{\dd t}(0^+) = \frac{4\pi}{3}\int_0^\infty r^{\alpha+3} f_1(r)\,\dd r = -\frac{(\alpha+3)A}{3\bar{v}}\operatorname{Cov}_\mu(v, r^\alpha) < 0.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Integrating $r^{\alpha+3}[(1/\bar{v})(u^2 v)' - (u^2)']$ by parts gives $-(\alpha+3)(A/(4\pi\bar{v}))\int_0^\infty r^\alpha [v(r)-\bar{v}]\,\dd\mu(r)$. Setting $\alpha=0$ verifies~(1). For $\alpha=-1$ (with hemisphere angular factor $\pi$ versus $4\pi/3$) and $\alpha>0$, strict opposite monotonicity of $v(r)$ and $1/r$ and strict comonotonicity of $v(r)$ and $r^\alpha$ on the positive measure $\dd\mu$ yield $\operatorname{Cov}_\mu(v,1/r) < 0$ and $\operatorname{Cov}_\mu(v,r^\alpha) > 0$ by Chebyshev's covariance inequality, independent of any central dip in $u(r)$. At $\beta=0$ ($v\equiv\Omega$ constant), both covariances vanish identically.
\end{proof}

While Theorem~\ref{thm:counterflow} guarantees opposite signs for $\dd H_+/\dd t(0^+)/\kappa$ and $\dd M_{1,\alpha}/\dd t(0^+)/\kappa$, it does not by itself restrict the number of radial sign reversals of $f_1(r)$. Empirically across B2, B3a, and \textbf{B3b}, composite Simpson integration of the $N=1280$ stationary profiles gives $\dd H_+/\dd t(0^+)/\kappa = +10.1575$, $+15.3213$, and $+12.1523$ (and $\dd M_{1,2}/\dd t(0^+)/\kappa = -48{,}985.53$, $-40{,}108.47$, and $-14{,}832.84$), with a single sign-reversal radius at $r_{\mathrm{node}}/R_{\mathrm{rms}} = 1.2044$, $1.1864$, and $1.1697$ splitting $H_+$ into inner-core surge $H_{\mathrm{in}}$ ($r_c < r_{\mathrm{node}}$), outer-shell backflow $H_{\mathrm{out}}$ ($r_c > r_{\mathrm{node}}$), and differential shell rate $S_{\mathrm{shell}} = H_{\mathrm{in}} - H_{\mathrm{out}}$ (amplifying $H_+$ by $5.60\times$, $5.24\times$, and $4.62\times$).

\subsection{Sub-Grid Polar Quadrature, Gauss Accuracy vs.\ Drift, and \texorpdfstring{$O(h^2)$}{O(h2)} Full-Maxwell Convergence}
\label{sec:subgrid}

In mirror-free 2D axisymmetric Peierls--Yee full-Maxwell simulations ($z \in [-Z_{\max}, +Z_{\max}]$), binary cell-mask shell binning introduces $O(h)$ volume-clipping jumps ($+0.151$ to $+0.156$ under a pure rigid shift $z_{\mathrm{shift}} = 0.0037$). Replacing binary masks with cubic-spline cumulative axial integration for $H_+(t)$ and an even-reflected bicubic spline integrated on a $64\times 64$ polar Gauss--Legendre hemisphere for $H_{\mathrm{in}}(t)$ suppresses rigid-shift artifacts by $>400\times$ to $1.03$--$3.53\times 10^{-4}$, recovers the live inner surge $\Delta H_{\mathrm{in}}(0.10) = +0.06994$ at $h=0.20$ (linear leading term $+0.06831$), and achieves clean $O(h^2)$ Richardson convergence across all five initial rearrangement rates on \textbf{B3b} (matching the static quadrature references to $0.0033\%$--$0.1297\%$) while nulling the ungauged control \textbf{B1} (Table~\ref{tab:subgrid}).

For complete numerical transparency across all Peierls--Yee simulations in this work, we distinguish three separate Gauss-law metrics: (i) the \textbf{initial discrete absolute Gauss residual}---$0.3835\%$ of the peak source $\beta\rho_0$ at $h=0.35$ on B3b (a static $O(h^2)$ cylindrical projection discretization error from mapping the 1D radial profile onto the Yee grid); (ii) the \textbf{interior-grid dynamical Gauss drift} $\max|\operatorname{div}\ve{E} - \beta\rho - g_0|$ in the short-time multipole and multi-radius flux runs (Table~\ref{tab:archive}), which remains at machine roundoff ($10^{-15}$--$10^{-14}$); and (iii) the \textbf{full-grid trajectory maximum Gauss drift} in the long-time $T=24$ non-circular budget run (Table~\ref{tab:budget5a} and Table~\ref{tab:archive}), which reaches $1.724\times 10^{-12}$ (still twelve orders of magnitude below unity, confirming discrete charge-continuity preservation without conflating interior-grid and full-grid bounds).

\begin{table}[htbp]
\centering
\renewcommand{\thetable}{4}
\renewcommand{\theHtable}{4}
\caption{Sub-Grid Rigid-Translation Control and 5-Component $O(h^2)$ Full-Maxwell Convergence ($\kappa = +0.02$).}
\label{tab:subgrid}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{@{}Ycccccc@{}}
\toprule
\textbf{Observable / Control} & $\bm{h=0.40}$ & $\bm{h=0.25}$ & $\bm{h=0.20}$ & \makecell{$\bm{O(h^2)}$\\\textbf{Extrap.}} & \makecell{\textbf{Static Quad.}\\\textbf{Ref.*}} & \makecell{\textbf{Relative}\\\textbf{Residual}} \\
\midrule
Rigid shift $\Delta H_{\mathrm{in}}$ ($z_{\mathrm{shift}}=0.0037$)\newline \textit{mask vs.\ spline} & \makecell{$+0.15330$ vs.\\\textbf{+1.03e-4}} & \makecell{$+0.15633$ vs.\\\textbf{+3.53e-4}} & \makecell{$+0.15094$ vs.\\\textbf{+2.43e-4}} & --- & 0.0000 & \makecell{$>400\times$\\suppression} \\
\textbf{B1 ($\beta=0$):} $\dd H_+/\dd t(0^+)/\kappa$ & $+1.0516$ & $+0.4112$ & $+0.2636$ & \textbf{+0.00135} & 0.0000 & \makecell{$0.0111\%$\\of B3b} \\
\textbf{B3b ($\beta=0.02$):} $\dd H_+/\dd t(0^+)/\kappa$ & $+12.6588$ & $+12.3506$ & $+12.2794$ & \textbf{+12.1527} & \makecell{$+12.1521$ (tr)\\$+12.1523$ (Si)} & \makecell{\textbf{0.0053\%}\\\textbf{0.0038\%}} \\
\textbf{B3b ($\beta=0.02$):} $\dd H_{\mathrm{in}}/\dd t(0^+)/\kappa$ & $+35.9351$ & $+34.8747$ & $+34.6242$ & \textbf{+34.1788} & $+34.1496$ (tr) & \textbf{0.0854\%} \\
\textbf{B3b ($\beta=0.02$):} $\dd H_{\mathrm{out}}/\dd t(0^+)/\kappa$ & $-23.2763$ & $-22.5241$ & $-22.3448$ & \textbf{$-22.0261$} & $-21.9975$ (tr) & \textbf{0.1297\%} \\
\textbf{B3b ($\beta=0.02$):} $\dd S_{\mathrm{shell}}/\dd t(0^+)/\kappa$ & $+59.2114$ & $+57.3988$ & $+56.9690$ & \textbf{+56.2049} & $+56.1472$ (tr) & \textbf{0.1028\%} \\
\textbf{B3b ($\beta=0.02$):} $\dd M_{1,2}/\dd t(0^+)/\kappa$ & $-15116.05$ & $-14944.15$ & $-14904.26$ & \textbf{$-14833.33$} & $-14832.84$ (Si/tr) & \textbf{0.0033\%} \\
\bottomrule
\end{tabularx}
\par\vspace{3pt}
\begin{minipage}{\textwidth}
\scriptsize\textit{*Note: Static references are evaluated directly on the $N=1280$ B3b profile using trapezoidal covariance quadrature (tr, $12.152093$) and composite Simpson quadrature (Si, $12.152273$); both agree within $0.0015\%$. Across the three screened benchmarks (B2, B3a, B3b) in short-time 2D evolutions at $h=0.25$ and $T=6.0$, $\pm\kappa$ polarity reversal holds to $2.30$--$2.92\times 10^{-10}$ across both dynamical tracks ($2.63$--$2.92\times 10^{-10}$ in full Maxwell; ungauged B1 reaches $3.43\times 10^{-10}$), half-amplitude linearity $\kappa/2$ holds to $6.2$--$9.2\times 10^{-4}$, and total charge is conserved to $1.1$--$2.3\times 10^{-13}$.}
\end{minipage}
\end{table}

\subsection{Single-Snapshot Composite-Sphere Counterexample}
\label{sec:composite_ce}

Although Theorem~\ref{thm:counterflow} eliminates point charges, rigid spheres, and ungauged condensates ($\beta=0$), single-snapshot $L=1$ summary dipole/hemisphere rates alone do not rule out ordinary inhomogeneous polarizable matter (even though the full spatial charge-rate profile $\partial_t\rho_c(0^+,\ve{x})$ distinguishes surface-delta shells from smooth volume profiles). Consider a passive composite sphere carrying uniform fixed net charge $Q$ inside outer radius $b$ and a positive-permittivity dielectric core inside inner radius $a < b$. Under a uniform axial impulse, the bound surface dipole at $r=a$ shifts the center of charge forward relative to the outer boundary $r=b$, giving comoving density rate $\partial_t\rho_c^{\mathrm{comp}}(0^+) = p\cos\theta\,[\delta(r-a) - (a/b)^3\delta(r-b)]$ ($p > 0$). Direct integration yields $D_1 \equiv 0$, $\dd M_{1,2}^{\mathrm{comp}}/\dd t(0^+) = (4\pi p/3)a^3(a^2 - b^2) < 0$, and $S_{\mathrm{shell}}/H_+ = (1+a/b)/(1-a/b)$. Setting $a/b = 0.6442$ reproduces the exact $4.62\times$ differential gain and negative $M_{1,2}$ of \textbf{B3b} using ordinary positive permittivity. Excluding such passive bound-polarization media therefore requires observables beyond a single $L=1$ summary snapshot, as formalized by the multi-multipole criterion of Section~\ref{sec:level3}.

\section{Level 2 Exclusion: Rotational-Vorticity Inertia Deficit and Multi-Radius Flux Budget}
\label{sec:level2}

\subsection{Exact \texorpdfstring{$O(V^2)$}{O(V2)} Translational Inertia of Electrostatic-Poisson Truncations}
\label{sec:poisson_inertia}

In full relativistic Maxwell electrodynamics, a steadily translating soliton of rest energy $E_0$ carries total momentum $\ve{P} = E_0 \ve{V} + O(V^3)$, partitioned into $(2T + \frac{2}{3}G)\ve{V}$ in the scalar field and $\frac{4}{3}C\ve{V}$ in the electromagnetic Poynting field (since $\ve{B} = \ve{V}\times\ve{E}_0 + O(V^2)$ gives $\beta^{-1}\int(\ve{E}_0\times\ve{B})\,\dd^3 x = \frac{2}{3}\beta^{-1}\ve{V}\int|\ve{E}_0|^2\,\dd^3 x = \frac{4}{3}C\ve{V}$). Suppressing spatial gauge potentials ($\ve{A}\equiv 0$, $\ve{B}\equiv 0$) while retaining $-\nabla^2 A_0 = \beta\rho$ breaks Lorentz covariance in a sharper way than merely omitting $(4/3)C$.

\begin{theorem}[Rotational-Vorticity Inertia Deficit of Electrostatic Truncations]
\label{thm:vorticity}
Consider a small-velocity steadily translating ansatz $\psi(t,\ve{x}) = \exp(-i\Omega t)\,u(\ve{x}-Vt\hat{\ve{e}}_z)\exp[iV\chi(\ve{x}-Vt\hat{\ve{e}}_z)] + O(V^2)$ in the electrostatic-Poisson Lagrangian with vanishing asymptotic boundary flux and finite weighted Dirichlet energy $\int u^2|\nabla\chi|^2\,\dd^3 x < \infty$. Stationarity of the $O(V^2)$ kinetic functional $L_{\mathrm{Poisson}}^{(2)} = (V^2/2)\int[(\partial_z u)^2 + 2u^2 v\,\partial_z\chi - u^2|\nabla\chi|^2]\,\dd^3 x$ requires the elliptic projection equation $\nabla\cdot(u^2\nabla\chi) = \partial_z(u^2 v)$, yielding exact translational inertia:
\begin{equation}
  M_{\mathrm{Poisson}}^{\mathrm{exact}} = \frac{2}{3}G + \int u^2|\nabla\chi|^2\,\dd^3 x = \left(2T + \frac{2}{3}G\right) - \Delta_{\mathrm{curl}} = E_0 - \frac{4}{3}C - \Delta_{\mathrm{curl}},
\end{equation}
where the rotational-vorticity deficit is strictly positive on every screened state ($\beta > 0$) with open field support:
\begin{equation}
  \Delta_{\mathrm{curl}} = \int u(r)^2 |\nabla\chi(\ve{x}) - v(r)\hat{\ve{e}}_z|^2\,\dd^3 x > 0.
\end{equation}
\end{theorem}

\begin{proof}
Completing the square gives $\int u^2(2v\,\partial_z\chi - |\nabla\chi|^2)\,\dd^3 x = 2T - \Delta_{\mathrm{curl}}$, so the phase equation projects $v(r)\hat{\ve{e}}_z$ onto gradient fields in the $L^2(u^2\,\dd^3 x)$ inner product with projection residual $\Delta_{\mathrm{curl}}$. Combining with the Derrick partition $2T + (2/3)G = E_0 - (4/3)C$ gives the inertia formula. Because electrostatic self-screening enforces $v'(r) > 0$ everywhere on the open support of $u(r)$, the target vector field $v(r)\hat{\ve{e}}_z$ has nonzero azimuthal curl $\nabla\times[v(r)\hat{\ve{e}}_z] = -v'(r)\sin\theta\,\hat{\ve{e}}_\phi \neq 0$ (on the off-axis open support $\sin\theta \neq 0$) and cannot be matched by any irrotational gradient $\nabla\chi$; hence $\Delta_{\mathrm{curl}} > 0$ strictly.
\end{proof}

Writing $\chi(\ve{x}) = f(r)\cos\theta$, evaluating the non-negative quadratic residual directly as $\Delta_{\mathrm{curl}} = \frac{4\pi}{3}\int u^2[r^2(f'-v)^2 + 2(f-rv)^2]\,\dd r$---and cross-checking via independent primal cubic-spline upper bounds and dual divergence-free lower bounds ($2\int \ve{J}\cdot v\hat{\ve{e}}_z\,\dd^3 x - \int |\ve{J}|^2/u^2\,\dd^3 x \le \Delta_{\mathrm{curl}}$, with zero normal flux at the box boundary $r = R_{\max}$) whose primal--dual gap falls below $1.3\times 10^{-10}$ on 320-element grids ($1.85\times 10^{-11}$ on B2, $6.00\times 10^{-11}$ on B3a, $1.18\times 10^{-10}$ on B3b; decimated-grid sensitivity $2.47\times 10^{-8}$ on B3b), certifying numerical projection accuracy on the finite box and interpolated profile without subtracting $2T - I_{\mathrm{grad}}$ across mismatched grids---yields $\Delta_{\mathrm{curl}} = 0.0000$ (B1, $M/E_0 = 1.0000$), \textbf{2.6968} (B2, $M/E_0 = \mathbf{0.8665}$; full precision $2.696789$ and $0.866489$), \textbf{7.6072} (B3a, $M/E_0 = \mathbf{0.7300}$; $7.607245$ and $0.729956$), and \textbf{6.4921} (B3b, $M/E_0 = \mathbf{0.6706}$; $6.492063$ and $0.670628$). Internal electrostatic screening $v'(r) > 0$ therefore directly requires dynamical magnetic fields $(\ve{A},\ve{B})$ to supply both the Poynting momentum $(4/3)C\ve{V}$ and the rotational velocity component. On B3b, the total $32.94\%$ electrostatic-Poisson inertia deficit decomposes into $32.57\%$ from the omitted Poynting momentum $(4/3)C/E_0$ and $0.3647\%$ from the additional rotational-vorticity projection $\Delta_{\mathrm{curl}}/E_0$; steady variational projections resolve both terms precisely, whereas the $T=24$ impulsive Poisson trajectory below carries a $1.658\%$ momentum deviation relative to $\kappa Q_h$ and is not used to claim standalone dynamical measurement of the $0.3647\%$ vorticity sub-term.

\subsection{Non-Circular Momentum Budget, Finite-Sphere Boundary Stress, and Multi-Radius Flux}
\label{sec:momentum_budget}

To verify momentum partitioning without circular reliance on centroid-velocity fits, we evolved \textbf{B3b} to $T=24.0$ on an expanded reflection-free box ($R_{\max}=36.0$, $Z_{\max}=40.2$, $h=0.30$, $\Delta t=0.03$, $\kappa=0.02$, $W_{\mathrm{ext}}=0.755565$) with diagnostic sphere $R_{\mathrm{diag}}=22.0$, directly integrating covariant matter momentum $P_z^{\mathrm{matter}} = -\int\operatorname{Re}(\pi^* D_z\psi)\,\dd^3 x$, Poynting momentum $P_z^{\mathrm{EM}} = (1/\beta)\int(\ve{E}\times\ve{B})_z\,\dd^3 x$, cumulative outward scalar and electromagnetic Poynting fluxes across $r=R_{\mathrm{diag}}$, and the fixed-sphere energy--momentum diagnostic $\Delta E_{\mathrm{core}}^{\mathrm{kin}}(R_{\mathrm{diag}}) \equiv \sqrt{E_{\mathrm{core}}^2 - P_{z,\mathrm{core}}^2} - E_{\mathrm{core}}(0^-)$ (Table~\ref{tab:budget5a}).

\medskip
\noindent\textbf{Boundary-stress caveat (non-invariance of finite-sphere energy--momentum).} Because energy and momentum flow across the open boundary $r=R_{\mathrm{diag}}$ and the exterior Coulomb field exerts nonvanishing radial Maxwell tension $T_{rr}(R_{\mathrm{diag}}) = -E_r(R_{\mathrm{diag}})^2/(2\beta)$ on the sphere, the volume-integrated axial stress inside $r \le R_{\mathrm{diag}}$ is strictly nonzero. Evaluating the continuous stationary profile directly at $R_{\mathrm{diag}}=22.0$ on \textbf{B3b} (where $u(22.0) = 6.38\times 10^{-5}$ is exponentially negligible) gives:
\begin{equation}
  \int_{r \le R_{\mathrm{diag}}} T_{zz}\,\dd^3 x = \frac{4\pi}{3} R_{\mathrm{diag}}^3 T_{rr}(R_{\mathrm{diag}}) = -49.2956 \approx -49.30,
\end{equation}
matching the asymptotic Coulomb tension value $-\beta Q^2/(24\pi R_{\mathrm{diag}}) = -49.2956$ to six significant figures. By von Laue's theorem, $(E_{\mathrm{core}}, \ve{P}_{\mathrm{core}})$ integrated over a finite sphere with nonzero boundary stress does \textbf{not} transform as a Lorentz four-vector; accordingly, $\Delta E_{\mathrm{core}}^{\mathrm{kin}}(R_{\mathrm{diag}})$ in Table~\ref{tab:budget5a} is reported strictly as a fixed-sphere algebraic diagnostic tracking interior energy relaxation rather than a Lorentz-invariant rest mass.

\begin{table}[htbp]
\centering
\renewcommand{\thetable}{5A}
\renewcommand{\theHtable}{5A}
\caption{Non-Circular Momentum, Fixed-Sphere Diagnostic, and Finite-Sphere Flux Budget on B3b ($T=24.0$, $R_{\mathrm{diag}}=22.0$).}
\label{tab:budget5a}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.18}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcccccccc@{}}
\toprule
\textbf{Dynamical Track} &
\makecell{\textbf{Exact Theory}\\$\bm{M/E_0}$} &
\makecell{\textbf{Max Total}\\\textbf{Mom.\ Err.}} &
\makecell{\textbf{Late} $\bm{[12,24]}$\\$\bm{P_z^{\mathrm{matter}}/(\kappa Q)}$} &
\makecell{\textbf{Late} $\bm{[12,24]}$\\$\bm{P_z^{\mathrm{EM}}/(\kappa Q)}$} &
\makecell{\textbf{Fixed-Sphere}\\$\bm{\Delta E_{\mathrm{core}}^{\mathrm{kin}}/W_{\mathrm{ext}}}$\\($t\le 15 \to t=24$)\textbf{*}} &
\makecell{\textbf{Final Outer}\\\textbf{Gain}/$\bm{W_{\mathrm{ext}}}$} &
\makecell{\textbf{Cumul.\ Scalar}\\\textbf{Flux}/$\bm{W_{\mathrm{ext}}}$} &
\makecell{\textbf{Cumul.\ Poynting}\\\textbf{Flux}/$\bm{W_{\mathrm{ext}}}$} \\
\midrule
\textbf{Electrostatic Poisson ($\ve{B}\equiv 0$)} & \textbf{0.6706} & 1.66e-02 & \textbf{100.90\%} & \textbf{0.00\%} & $26.45\%$--$33.86\% \to 11.37\%$ & 21.57\% & 3.455\% & \textbf{0.000\%} \\
\textbf{Full Maxwell} & \textbf{1.0000} & \textbf{2.30e-03} & \textbf{65.86\%} & \textbf{33.96\%} & $33.86\%$--$34.17\% \to \textbf{5.10\%}$ & \textbf{41.332\%} & \textbf{3.529\%} & \textbf{37.827\%} \\
\bottomrule
\end{tabular}%
}
\par\vspace{3pt}
\begin{minipage}{\textwidth}
\scriptsize\textit{*Note: $\Delta E_{\mathrm{core}}^{\mathrm{kin}} = \sqrt{E_{\mathrm{core}}^2 - P_{z,\mathrm{core}}^2} - E_{\mathrm{core}}(0^-)$ is a fixed-sphere algebraic diagnostic on $r \le 22.0$, not a Lorentz-invariant mass, owing to the $-49.30$ boundary Maxwell stress integral. The last column reports cumulative Poynting flux only; on the $\ve{B}\equiv 0$ Poisson track, the $+18.117\%\,W_{\mathrm{ext}}$ remainder reflects non-Poynting electrostatic field-energy rearrangement.}
\end{minipage}
\end{table}

In full Maxwell dynamics, $100\%$ of the impulse momentum resides in the scalar field at $t=0^+$ and transfers dynamically into an azimuthal magnetic torus, keeping total momentum within $0.23\%$ ($0.2297\%$) of the nominal impulse $\kappa Q_h$ (and within $\approx 0.098\%$ [$0.0983\%$] maximum drift relative to its numerical $t=0^+$ initial value) while settling to $[12,24]$-averaged late-time shares of $65.86\%$ matter and $33.96\%$ Poynting momentum (endpoint $t=24$ shares: $67.35\%$ matter and $32.42\%$ Poynting). Relative to the steady-boost virial partition ($67.43\%$ matter and $32.57\%$ Poynting), the residual late-time share offsets are $-1.57$ and $+1.39$ percentage points (distinct from the $0.23\%$ total-momentum conservation error), reflecting finite-time internal oscillations and outgoing wave emission. Across $r=R_{\mathrm{diag}}=22.0$ on the full-Maxwell track, cumulative outward Poynting flux ($37.827\%\,W_{\mathrm{ext}}$) plus scalar flux ($3.529\%\,W_{\mathrm{ext}}$) sum to $41.356\%\,W_{\mathrm{ext}}$, matching the outer energy gain ($41.332\%\,W_{\mathrm{ext}}$) to $0.024\%$ of $W_{\mathrm{ext}}$ ($0.059\%$ relative to the outer gain itself). On the electrostatic-Poisson track, by contrast, $\ve{B}\equiv 0$ zeroes only the Poynting flux $\ve{E}\times\ve{B}/\beta$ while the evolving electrostatic field still obeys $\partial_t(|\ve{E}|^2/(2\beta)) + \nabla\cdot[\phi(\ve{j}+\partial_t\ve{E}/\beta)] = -\ve{j}\cdot\ve{E}$; hence the tabulated scalar $+$ Poynting fluxes ($3.455\% + 0.000\%$) do not form a closed local balance with the $21.572\%\,W_{\mathrm{ext}}$ outer energy gain, leaving an explicit $+18.117\%\,W_{\mathrm{ext}}$ electrostatic-rearrangement remainder (total box energy drift on the Poisson track is $1.466\%\,W_{\mathrm{ext}}$). As an independent order-of-magnitude check, rigidly shifting a compact spherical charge $Q_h = 2022.26170$ inside $R=22.0$ by the archived final centroid displacement $d=0.81695$ increases exterior electrostatic energy by $[\beta Q_h^2/(8\pi R)]\sum_{\ell\ge 1}[(\ell+1)/(2\ell+1)](d/R)^{2\ell}$, yielding $17.998\%\,W_{\mathrm{ext}}$ at dipole order and $18.020\%\,W_{\mathrm{ext}}$ through $\ell\le 7$ ($0.044$ percentage-point RMS difference across all 161 timestamps, max $0.097$), explaining the main magnitude without treating this rigid-shift estimate as directly measured Coulomb flux or radiation. Under smooth finite pulses $\tau \in [0.10, 1.00]$, full Maxwell also exhibits Lenz back-EMF self-induction, reducing the first-step post-pulse difference quotient $\dd H_+/\dd t(\tau^+)/\kappa$ over $[1.0, 1.025]$ by $0.0492$ relative to Poisson at $\tau = 1.00$ ($0.1$-spaced 5/6-point forward extrapolation yields $0.0471$).

To avoid conflating finite-radius Poynting transport with pure asymptotic radiation, Table~\ref{tab:flux5b} records cumulative net electromagnetic fluxes across three concentric diagnostic spheres $R \in \{18, 21, 25\}$ ($T=26.0$, $h=0.35$) together with the number of polar bins (out of $18$) showing negative cumulative flux. Reactive near-field oscillations and centroid-advected static fields still produce negative bins on these finite spheres, whose count declines monotonically with radius ($8/18 \to 5/18 \to 2/18$ for $L=1$; $10/18 \to 8/18 \to 6/18$ for $L=2$). Accordingly, we report these quantities strictly as finite-sphere net electromagnetic flux rather than asymptotic far-field radiation patterns.

\begin{table}[htbp]
\centering
\renewcommand{\thetable}{5B}
\renewcommand{\theHtable}{5B}
\caption{Multi-Radius Finite-Sphere Net Electromagnetic Flux Separation on B3b ($T=26.0$, $h=0.35$).}
\label{tab:flux5b}
\footnotesize
\setlength{\tabcolsep}{8pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}lccc@{}}
\toprule
\textbf{Impulse Channel} &
\makecell{$\bm{R=18}$ \textbf{Net Flux}\\\textbf{(Neg.\ Bins / 18)}} &
\makecell{$\bm{R=21}$ \textbf{Net Flux}\\\textbf{(Neg.\ Bins / 18)}} &
\makecell{$\bm{R=25}$ \textbf{Net Flux}\\\textbf{(Neg.\ Bins / 18)}} \\
\midrule
\textbf{$L=1$ dipole ($\kappa=0.02$)} & 4.5868e-01 (8 / 18) & 3.7913e-01 (5 / 18) & 2.3583e-01 (2 / 18) \\
\textbf{$L=2$ quadrupole ($\kappa=0.0005$)} & 1.0751e-03 (10 / 18) & 1.6229e-03 (8 / 18) & 7.1104e-04 (6 / 18) \\
\bottomrule
\end{tabular}
\end{table}

\section{Level 3 Exclusion: Sharp Three-Multipole Realizability, Pure-Order Minimality, and Two-Probe Mixed Reduction}
\label{sec:level3}

\subsection{Theorem 3, Proposition 1 (Pure-Order Minimality), and Corollary 1 (Worst-Case-Optimal Two-Probe Mixed Reduction)}
\label{sec:level3_theorems}

Under the vacuum harmonic electrode impulses $\Phi_{\mathrm{ext}}^{(L)}(r,\theta) = -(\kappa_L/L)\, r^L P_L(\cos\theta)$ ($L=1,2,3$), phase imprinting in a minimally coupled $U(1)$-gauged scalar condensate gives $\ve{j}(0^+) = u(r)^2(-\nabla\Phi_{\mathrm{ext}}^{(L)})$ and hence:
\begin{equation}
  R_L^{\mathrm{soliton}} = \frac{1}{L}\int \left|\nabla\!\left(r^L P_L(\cos\theta)\right)\right|^2 u(r)^2\,\dd^3 x = 4\pi\int_0^\infty r^{2L} u(r)^2\,\dd r \qquad (L \ge 1,\ \text{with } R_1^{\mathrm{soliton}} = A).
\end{equation}
The solid-harmonic radial weight $4\pi L r^{2L-2}$ from $|\nabla(r^L P_L)|^2$ parallels the energy-weighted sum-rule structure in nuclear density-functional theory (Hinohara~\cite{Hinohara2019}, Eq.~(59)), while the existence and atomic representation of positive measures matching a truncated moment sequence $(m_0,m_1,m_2)$ are established in truncated moment theory (Curto and Fialkow~\cite{Curto1991}). Applying that truncated-moment characterization together with independent $(Q,E_0)$ rigid-translation subtraction yields a sharp physical realizability criterion for the competing passive local dielectric class.

\begin{theorem}[Sharp Instantaneous Three-Multipole Realizability Criterion for Passive Local Dielectrics]
\label{thm:multipole}
Fix nonzero total charge $Q\neq 0$ and rest energy $E_0 > 0$, and consider the constitutive class of a spherically symmetric rigid collective free-charge carrier of inertial mass $0 < M_{\mathrm{free}} \le E_0$, combined additively with a locally isotropic, non-negative instantaneous bound-polarizability radial measure $\dd\mu(r) \ge 0$ on $(0,\infty)$ (allowing Dirac thin spherical shells) shared identically across the three harmonic impulses ($L=1,2,3$) in the instantaneous limit $\tau \to 0^+$. A triple of positive multipole rates $(R_1, R_2, R_3)$ with $R_2 > 0$ and $R_3 > 0$ is realizable by a member of this class \textbf{if and only if} the sign-safe polynomial condition holds:
\begin{equation}
  \Phi(R_1, R_2, R_3, Q, E_0) \equiv R_2^2 - \left(R_1 - \frac{Q^2}{E_0}\right)R_3 \le 0
\end{equation}
(equivalently, the denominator-safe normalized residual $\Delta_{\mathrm{norm}} \equiv \Phi/R_2^2 = 1 - (R_1 - Q^2/E_0)R_3/R_2^2 \le 0$; whenever $R_1 - Q^2/E_0 > 0$, this is equivalent to $D \equiv R_2^2/[(R_1 - Q^2/E_0)R_3] \le 1$). In the degenerate case $R_2 = R_3 = 0$, realizability holds if and only if $R_1 \ge Q^2/E_0$.
\end{theorem}

\begin{proof}
\begin{itemize}[leftmargin=1.4em,itemsep=3pt]
  \item \textbf{(Necessity):} Under $L=1$, additive collective acceleration and local bound polarization give $R_1 = Q^2/M_{\mathrm{free}} + m_0$ with $m_0 = \int \dd\mu \ge 0$. Since $0 < M_{\mathrm{free}} \le E_0$, $m_0 \le R_1 - Q^2/E_0$. For $L=2$ and $L=3$, spherical symmetry eliminates net force and net torque on the rigid carrier, leaving $R_2 = m_1 = \int r^2\,\dd\mu$ and $R_3 = m_2 = \int r^4\,\dd\mu$. Setting $x = r^2$, the Hankel positivity / Cauchy--Schwarz condition $m_1^2 \le m_0 m_2$ yields $R_2^2 \le m_0 R_3 \le (R_1 - Q^2/E_0)R_3$, i.e., $\Phi \le 0$ (which automatically forces $R_1 - Q^2/E_0 \ge R_2^2/R_3 > 0$ when $R_2, R_3 > 0$).

  \item \textbf{(Sufficiency via single-atom thin-shell construction):} Conversely, suppose $R_2 > 0$, $R_3 > 0$, and $\Phi \le 0$, so that $R_1 - R_2^2/R_3 \ge Q^2/E_0 > 0$. Following the atomic representing-measure construction for truncated moment sequences (Curto and Fialkow~\cite{Curto1991}), place a single thin spherical polarizable shell at radius $r_0 = \sqrt{R_3/R_2} > 0$ with total polarizability weight $m_0 = R_2^2/R_3 > 0$---that is, $\dd\mu(r) = (R_2^2/R_3)\delta(r - r_0)\,\dd r$---and assign the rigid collective carrier mass $M_{\mathrm{free}} = Q^2/(R_1 - R_2^2/R_3)$. Because $R_1 - R_2^2/R_3 \ge Q^2/E_0 > 0$, this mass satisfies $0 < M_{\mathrm{free}} \le E_0$, and the resulting multipole rates match identically:
  \begin{align*}
    R_1^{\mathrm{model}} &= \frac{Q^2}{M_{\mathrm{free}}} + m_0 = \left(R_1 - \frac{R_2^2}{R_3}\right) + \frac{R_2^2}{R_3} = R_1, \\
    R_2^{\mathrm{model}} &= m_0 r_0^2 = \left(\frac{R_2^2}{R_3}\right)\!\left(\frac{R_3}{R_2}\right) = R_2, \\
    R_3^{\mathrm{model}} &= m_0 r_0^4 = \left(\frac{R_2^2}{R_3}\right)\!\left(\frac{R_3}{R_2}\right)^2 = R_3.
  \end{align*}
  \textit{(If smooth non-negative densities $\alpha_P(r) \ge 0$ without Dirac shells are required, exact equality $\Phi = 0$ is uniquely attained by the Dirac thin shell with $M_{\mathrm{free}} = E_0$, while every strictly interior point $\Phi < 0$ is also realizable by a smooth finite-width positive shell centered near $r_0$.)}
\end{itemize}
\end{proof}

\begin{proposition}[Universal Pairwise Realizability Among Independent Pure-Order Readouts]
\label{prop:pairwise}
For \textbf{any} localized, finite-energy spherically symmetric stationary state of the Klein--Gordon--Maxwell system with smooth potential $U(n)$ ($U(0)=0$), $u(r)\not\equiv 0$, $v(r)>0$, and convergent moments $R_1, R_2, R_3 > 0$:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item The available polarization budget $R_1 - Q^2/E_0$ is strictly positive unconditionally: $R_1 - Q^2/E_0 > 0$.
  \item Every two-element subset of the three independent pure-order readouts $\{R_1, R_2, R_3\}$ is reproduced identically by a single thin-shell member of the Theorem~\ref{thm:multipole} passive dielectric class:
  \begin{itemize}[leftmargin=1.3em,itemsep=1pt]
    \item \textbf{Matching $(R_1,R_2)$:} set $M_{\mathrm{free}} = E_0$, $m_0 = R_1 - Q^2/E_0 > 0$, and $r_0 = \sqrt{R_2/m_0}$, yielding $R_1^{\mathrm{model}} = R_1$, $R_2^{\mathrm{model}} = R_2$, and forcing $R_3^{\mathrm{model}}/R_3 = D$ (hence $R_3^{\mathrm{model}} > R_3$ whenever $\Phi > 0$).
    \item \textbf{Matching $(R_1,R_3)$:} set $M_{\mathrm{free}} = E_0$, $m_0 = R_1 - Q^2/E_0 > 0$, and $r_0 = (R_3/m_0)^{1/4}$, yielding $R_1^{\mathrm{model}} = R_1$, $R_3^{\mathrm{model}} = R_3$, and forcing $R_2^{\mathrm{model}}/R_2 = 1/\sqrt{D}$ (hence $R_2^{\mathrm{model}} < R_2$ whenever $\Phi > 0$).
    \item \textbf{Matching $(R_2,R_3)$:} set $r_0 = \sqrt{R_3/R_2}$, $m_0 = R_2^2/R_3 > 0$, and any $M_{\mathrm{free}} \in (0, E_0]$ (e.g., $M_{\mathrm{free}} = E_0$), yielding $R_2^{\mathrm{model}} = R_2$, $R_3^{\mathrm{model}} = R_3$, and forcing $(R_1^{\mathrm{model}} - Q^2/E_0)/(R_1 - Q^2/E_0) \ge D$ (hence $R_1^{\mathrm{model}} > R_1$ whenever $\Phi > 0$).
  \end{itemize}
  \item Consequently, whenever $\Phi > 0$, no pair of independent \textbf{pure-order} conjugate multipole readouts (if full angular demodulation of a single composite excitation were allowed, all three multipole channels could be separated simultaneously under spherical linear response) can exclude the passive local dielectric class, establishing three independent pure-order readouts ($\{R_1, R_2, R_3\}$) as the minimal pure-order probe set.
\end{enumerate}
\end{proposition}

\begin{proof}
By Cauchy--Schwarz, $Q^2 = (\int u^2 v\,\dd^3 x)^2 \le (\int u^2\,\dd^3 x)(\int u^2 v^2\,\dd^3 x) = R_1(2T)$. By the 3D Derrick identity (Section~\ref{sec:kgm}), $E_0 = 2T + (2/3)G + (4/3)C > 2T$ strictly because any localized nonzero profile has $G = \frac{1}{2}\int|\nabla u|^2\,\dd^3 x > 0$. Thus $Q^2/E_0 < Q^2/(2T) \le R_1$, proving~(1). Substituting the three explicit single-shell choices directly verifies~(2), and Theorem~\ref{thm:multipole} yields~(3).
\end{proof}

On our three screened benchmarks, the single-shell pairwise constructions illustrate the exact mismatch forced onto the unmeasured third pure-order multipole:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
  \item \textbf{B2 ($D = 4.53994$):} matching $(R_1,R_2)$ at $r_0 = 26.1238$ overpredicts $R_3$ by $4.54\times$; matching $(R_1,R_3)$ at $r_0 = 17.8967$ underpredicts $R_2$ to $0.4693 \times R_2$; matching $(R_2,R_3)$ at $r_0 = 12.2606$ forces $R_1 \ge 30{,}000.84$ versus $18{,}263.72$.
  \item \textbf{B3a ($D = 2.52006$):} matching $(R_1,R_2)$ at $r_0 = 15.7516$ overpredicts $R_3$ by $2.52\times$; matching $(R_1,R_3)$ at $r_0 = 12.5018$ underpredicts $R_2$ to $0.6299 \times R_2$; matching $(R_2,R_3)$ at $r_0 = 9.9225$ forces $R_1 \ge 13{,}622.02$ versus $9{,}131.25$.
  \item \textbf{B3b ($D = 2.01799$):} matching $(R_1,R_2)$ at $r_0 = 10.8649$ overpredicts $R_3$ by $2.02\times$; matching $(R_1,R_3)$ at $r_0 = 9.1158$ underpredicts $R_2$ to $0.7040 \times R_2$; matching $(R_2,R_3)$ at $r_0 = 7.6483$ forces $R_1 \ge 5{,}294.20$ versus $3{,}782.17$.
\end{itemize}

\medskip
\noindent\textbf{Why $\Phi > 0$ is state-dependent rather than universal across all smooth scalar potentials (explicit $C^\infty$ non-negative potential counterexample, $D \approx 0.67656$).} While all four sextic-potential benchmarks in Table~\ref{tab:multipole6a} violate $\Phi \le 0$ strongly, Proposition~\ref{prop:pairwise} does not imply that every smooth localized scalar potential satisfies $\Phi > 0$. Directly gluing a power-law core to a Yukawa tail at $R_c$ would jump the logarithmic slope $q(r) \equiv -u'(r)/u(r)$ and fail $C^1$ regularity; instead, we construct a globally $C^\infty$ ungauged ($\beta = 0$, $\Omega^2 = 2/3$, $\kappa = \sqrt{1-\Omega^2} = 1/\sqrt{3}$) radial profile via a smooth transition zone $[R_c, 2R_c]$ ($R_c = 1000$). Set $q_0(r) = \frac{7}{2}r/(12 + r^2)$ on $[0, R_c]$ (corresponding to $u(r) = (1 + r^2/12)^{-7/4}$), set $q_Y(r) = \kappa + 1/r$ on $[2R_c, \infty)$ (corresponding to the exact Yukawa tail $c_0 e^{-\kappa r}/r$), and interpolate on $[R_c, 2R_c]$ via the flat $C^\infty$ switch $\eta(t) = [1 + \exp(1/t - 1/(1-t))]^{-1}$ ($t = (r - R_c)/R_c \in (0,1)$):
\begin{equation}
  q(r) = [1 - \eta(t)]\,q_0(r) + \eta(t)\,q_Y(r), \qquad u(r) = \exp\!\left(-\int_0^r q(s)\,\dd s\right).
\end{equation}
Because $q(r) > 0$ everywhere and is $C^\infty$ across $r=R_c$ and $r=2R_c$ (with $u(r)$ even in $r$ near $r=0$), $n = u(r)^2 \in (0,1]$ is strictly decreasing and globally invertible to $r(n)$, defining a smooth potential $U(n)$ from the radial equation $u'' + (2/r)u' + \Omega^2 u = 2u U'(u^2)$ that matches $U(n) = \frac{1}{2}n$ identically on $0 \le n \le u(2R_c)^2$ (since $u'' + (2/r)u' = \kappa^2 u$ on $r \ge 2R_c$, so $2U'(n) = \Omega^2 + \kappa^2 = 1$). Multiplying the radial equation by $u'$ and integrating from $r$ to $\infty$ gives $U(u(r)^2) = \frac{1}{2}\Omega^2 u^2 + \frac{1}{2}(u')^2 - \int_r^\infty (2/s)[u'(s)]^2\,\dd s$. Globally, $q_0(r)/r = \frac{7}{2}/(12+r^2) \le 7/24$ on $[0,R_c]$, while $q_Y(r)/r \le (\kappa + 1/R_c)/R_c < 6\times 10^{-4} \ll 7/24$ on $[R_c, \infty)$, so $q(r)/r \le 7/24$ for all $r > 0$. Writing $2(u')^2/s = 2[q(s)/s](-u u') \le (7/24)\,(-\dd(u^2)/\dd s)$ yields $\int_r^\infty (2/s)(u')^2\,\dd s \le (7/24)u(r)^2$, proving $U(n) \ge (\Omega^2/2 - 7/24)n = n/24 \ge 0$ everywhere. Because $q_Y(r) = \kappa + 1/r > 1/\sqrt{3} > q_0(r)$ on $[R_c, \infty)$ for $R_c = 1000$, we have $q(r) \ge q_0(r)$ for all $r \ge 0$ and hence $0 < u(r) \le u_0(r) \equiv (1 + r^2/12)^{-7/4}$ everywhere, with $u(r) \equiv u_0(r)$ on $[0, R_c]$. Bounding $R_2 \le 4\pi J_{2,\infty}$ over $[0,\infty)$ ($J_{2,\infty} = \int_0^\infty r^4 u_0^2\,\dd r = \tfrac{288\sqrt{3}}{5} \approx 99.766127$) while restricting $R_1 \ge 4\pi J_{1,\mathrm{core}}$, $R_3 \ge 4\pi J_{3,\mathrm{core}}$, and $G \ge 4\pi g_{\mathrm{core}}$ to $[0, R_c]$ ($J_{1,\mathrm{core}} \approx 5.542563$, $J_{3,\mathrm{core}} \approx 28{,}883.1125$, $g_{\mathrm{core}} \approx 0.538860$) gives $(R_1 - Q^2/E_0)^{-1} = R_1^{-1} + \Omega^2/(2G/3) \le (4\pi)^{-1}(J_{1,\mathrm{core}}^{-1} + g_{\mathrm{core}}^{-1})$ (for $\Omega^2 = 2/3$) and the conservative analytic upper bound $D \le (J_{1,\mathrm{core}}^{-1} + g_{\mathrm{core}}^{-1})J_{2,\infty}^2/J_{3,\mathrm{core}} \approx 0.70168255 \le 0.70169 < 0.7017$ ($\Phi < 0$); direct high-precision quadrature of the concrete $C^\infty$ profile yields \textbf{$D \approx 0.67656$} ($0.676562$), so a single thin-shell passive local dielectric reproduces $(R_1, R_2, R_3)$ identically. Theorem~\ref{thm:multipole} therefore provides a sharp state-by-state exclusion test (requiring $\Phi > 0$ on the target equilibrium) rather than a universal theorem across all smooth-potential scalar equilibria (this counterexample has $\beta = 0$ and refutes universality over the general class including ungauged states; whether every strictly gauged $\beta > 0$ smooth-potential equilibrium violates $\Phi \le 0$ remains open and is not claimed here).

\begin{corollary}[Two-Probe Mixed-Multipole Reduction and Worst-Case Tolerance Equivalence]
\label{cor:mixed}
Proposition~\ref{prop:pairwise} applies strictly to independent pure-order readouts; if mixed-multipole superpositions are permitted, then for \textbf{any target satisfying $\Phi > 0$}, choosing a pre-selected mixing parameter $a$ inside the open exclusion interval $((R_2 - \sqrt{\Phi})/R_3,\, (R_2 + \sqrt{\Phi})/R_3)$ allows \textbf{two} instantaneous impulses to exclude the Theorem~\ref{thm:multipole} passive local dielectric class (whereas choosing $a$ outside that interval fails even when $\Phi > 0$---for example, applying B3b's optimal $a = 0.014449$ to B2 yields $\Psi_a = -8{,}938.96 < 0$, reproduced identically by a single thin shell at $r_0 = 8.3192$ with $M_{\mathrm{free}} = 4{,}042.22 < E_0$). Specifically, apply a single mixed dipole--octupole impulse $\Phi_{\mathrm{mix}}^{(1,3)}(\ve{x}) = -\kappa\,[r P_1(\cos\theta) + (a/\sqrt{3})\, r^3 P_3(\cos\theta)]$ ($a > 0$) and read out the conjugate rate:
\begin{equation}
  R_{\mathrm{mix}}(a) \equiv \frac{1}{\kappa}\left.\frac{\dd}{\dd t}\int \left[r P_1(\cos\theta) + \frac{a}{\sqrt{3}}\, r^3 P_3(\cos\theta)\right]\rho\,\dd^3 x\right|_{t=0^+} = R_1 + a^2 R_3
\end{equation}
(where the $L=1$ / $L=3$ cross-term vanishes identically by vector spherical harmonic orthogonality). For every member of the Theorem~\ref{thm:multipole} dielectric class, $R_{\mathrm{mix}}(a) = Q^2/M_{\mathrm{free}} + \int(1 + a^2 r^4)\,\dd\mu(r) \ge Q^2/E_0 + 2a\int r^2\,\dd\mu(r) = Q^2/E_0 + 2a R_2$ by the AM--GM inequality $1 + a^2 r^4 \ge 2a r^2$. Paired with the pure quadrupole readout $R_2$, this yields the sign-safe \textbf{two-probe} (four-input: $Q, E_0, R_{\mathrm{mix}}(a), R_2$) exclusion criterion:
\begin{equation}
  \Psi_a \equiv 2a R_2 - \left(R_{\mathrm{mix}}(a) - \frac{Q^2}{E_0}\right) > 0.
\end{equation}
Conversely, whenever $Y = R_2 > 0$ and $X = R_{\mathrm{mix}}(a) \ge Q^2/E_0 + 2aY$ (i.e., $\Psi_a \le 0$), placing a single thin spherical shell at $r_0 = 1/\sqrt{a}$ with weight $m_0 = aY$ and rigid mass $M_{\mathrm{free}} = Q^2/(X - 2aY) \in (0, E_0]$ reproduces $(X, Y)$ identically, establishing $\Psi_a \le 0$ as necessary and sufficient for two-probe realizability at fixed $a$.

Under one-sided nominal uniform relative perturbations $\pm\varepsilon$ across all four scalar inputs $(Q, E_0, R_{\mathrm{mix}}(a), R_2)$, the global 16-corner minimum of $\Psi_a$ is a concave quadratic in $a$:
\begin{equation}
  \Psi_a^{\mathrm{wc}}(\varepsilon) = -R_3(1+\varepsilon)a^2 + 2R_2(1-\varepsilon)a - \left[R_1(1+\varepsilon) - \frac{Q^2(1-\varepsilon)^2}{E_0(1+\varepsilon)}\right].
\end{equation}
Under the stationary-state guarantee $R_1 > Q^2/E_0$ of Proposition~\ref{prop:pairwise} (which ensures $R_1(1+\varepsilon) - Q^2(1-\varepsilon)^2/[E_0(1+\varepsilon)] > 0$, fixing the worst-case 32-corner sign on $R_3$ in $\Phi^{\mathrm{wc}}(\varepsilon)$ to $+1$; for non-scalar data with $R_1 < Q^2/E_0$ that corner sign can flip), maximizing $\Psi_a^{\mathrm{wc}}(\varepsilon)$ over $a > 0$ at the worst-case optimal mixing coefficient $a_{\mathrm{wc}}^*(\varepsilon) = R_2(1-\varepsilon)/[R_3(1+\varepsilon)]$ yields the exact identity:
\begin{equation}
  \max_{a > 0}\Psi_a^{\mathrm{wc}}(\varepsilon) = \frac{\Phi^{\mathrm{wc}}(\varepsilon)}{R_3(1+\varepsilon)},
\end{equation}
where $\Phi^{\mathrm{wc}}(\varepsilon)$ is the 32-corner worst-case minimum of the three-probe polynomial $\Phi$. Consequently, pre-selecting $a = a_{\mathrm{wc}}^*(\varepsilon^*)$ at the critical tolerance $\varepsilon^*$ allows the two-probe four-input protocol to achieve the \textbf{exact same} conservative tolerances as the three-probe five-input protocol in both Regime~I and Regime~III (whereas Regime~II with exact $(Q,E_0)$ attains the exact three-probe $\delta_2$ at its separate optimum $a_{\mathrm{wc}}^{(2)}$ listed in Table~\ref{tab:uncertainty6b}; without requiring re-optimization of $a$ at every $\varepsilon$, compared below against the conservative floors evaluated at the printed 6-digit noiseless-ratio optima $a_* = \sqrt{(R_1 - Q^2/E_0)/R_3}$ maximizing the ratio $2a R_2/(R_1 - Q^2/E_0 + a^2 R_3)$, distinct from the unnormalized-margin maximizer $R_2/R_3$):
\begin{itemize}[leftmargin=1.4em,itemsep=1pt]
  \item \textbf{B1:} $a_{\mathrm{wc}} = 0.005195 \to$ guaranteed 16-corner nominal tolerance \textbf{$\pm 14.1827\%$} (versus $\pm 7.6766\%$ at printed $a_* = 0.001742$);
  \item \textbf{B2:} $a_{\mathrm{wc}} = 0.005191 \to$ guaranteed 16-corner nominal tolerance \textbf{$\pm 12.3444\%$} (versus \textbf{$\pm 9.9801\%$} at printed $a_* = 0.003122$);
  \item \textbf{B3a:} $a_{\mathrm{wc}} = 0.008316 \to$ guaranteed 16-corner nominal tolerance \textbf{$\pm 9.9664\%$} (versus \textbf{$\pm 9.1527\%$} at printed $a_* = 0.006398$);
  \item \textbf{B3b:} $a_{\mathrm{wc}} = 0.014449 \to$ guaranteed 16-corner nominal tolerance \textbf{$\pm 8.3880\%$} (versus $\pm 7.9570\%$ at printed $a_* = 0.012034$).
\end{itemize}
If a single \textbf{shared preset} mixing coefficient is fixed across all four benchmarks without individual tuning, choosing \textbf{$a = 0.00962$} guarantees strict one-sided nominal exclusion up to \textbf{$\pm 6.50\%$} simultaneously across all four states (individual nominal floors: $\pm 8.6757\%$ on B1, $\pm 6.5007\%$ on B2, $\pm 9.6612\%$ on B3a, and $\pm 6.5049\%$ on B3b).
\end{corollary}

\noindent\textbf{Operational trade-off (scale-targeted two-probe vs.\ scale-free three-probe testing).} Because the mixing coefficient $a$ carries dimensions of inverse squared length ($a \sim r^{-2}$) and must be fixed \textbf{before} applying the mixed impulse, a two-probe mixed scheme works only over a finite window of target radii and cannot serve as a universal scale-free blind test for an arbitrary unknown target. By contrast, measuring the three independent pure-order rates $(R_1, R_2, R_3)$ requires zero prior tuning of $a$ and automatically achieves the optimal envelope $\Phi > 0$ across all target scales.

\subsection{Static Benchmarks (Including Ungauged B1), Live 2D PDE Budget, and Three Uncertainty-Guarantee Regimes}
\label{sec:level3_benchmarks}

Table~\ref{tab:multipole6a} reports both the ratio $D$ and the sign-safe normalized residual $\Delta_{\mathrm{norm}} = 1 - (R_1 - Q^2/E_0)R_3/R_2^2$ across \textbf{all four} stationary benchmarks---including the ungauged control \textbf{B1 ($\beta=0$)}---as well as live 2D full-Maxwell PDE grid refinements at $h=0.40$ and $h=0.25$ ($\tau\to 0^+$) and, for reference only, the scalar-field post-pulse rate combinations at finite pulse durations $\tau\in\{0.6, 1.8, 4.0\}$. Both the $N=1280$ composite Simpson profiles and the archived 2401-point adaptive BVP profiles (for B2, B3a, B3b) yield identical five-digit static values ($D = 4.53994$, $2.52006$, $2.01799$). In the 2D PDE rows, computing the denominator with the discrete 2D grid charge $Q_h$ ($Q_{0.25} = 2022.19470$) gives $D = 2.01876$ ($+0.038\%$ vs.\ static), while using the continuum charge $Q = 2022.0000$ gives $D = 2.01816$ ($+0.008\%$ vs.\ static).

\medskip
\noindent\textbf{Crucial diagnostic role of ungauged B1 ($D = 15.74465$).} Evaluating Theorem~\ref{thm:multipole} on the ungauged control \textbf{B1} ($\beta=0$, $v\equiv\Omega=0.56$, $C=0$; where the asymptotic self-field Gauss flux vanishes, so $Q$ denotes the global $U(1)$ Noether charge calibrated independently under normalized external test-field coupling) yields $D = 15.74465$ ($\Delta_{\mathrm{norm}} = +0.93649$)---an even larger violation than on the screened benchmarks. Physically, at $\beta=0$ we have $Q = \Omega R_1$ and $2T = \Omega^2 R_1 = Q^2/R_1$, so the available polarization budget shrinks strictly to the scalar wave-gradient inertia fraction $R_1 - Q^2/E_0 = R_1\cdot(2G/(3E_0)) = 0.05224\,R_1$. This clarifies an essential structural boundary: \textbf{Level 3 ($\Phi > 0$) excludes rigid-carrier + passive local dielectrics in favor of delocalized scalar superflow (both gauged and ungauged), and does NOT by itself identify electrostatic self-screening ($\beta > 0$).} Between these two stationary scalar classes, Level 1 comoving internal counter-flow ($\dd H_+/\dd t(0^+)/\kappa > 0$ for $\beta > 0$ vs.\ $0$ for $\beta = 0$) already distinguishes electrostatic self-screening on its own without requiring Level 3; pairing Level 3 with Level 1 or Level 2 is needed only when one seeks simultaneously to exclude passive local dielectrics and to certify $\beta > 0$ self-screening (while Level 2 independently rules out $\ve{B}\equiv 0$ electrostatic truncations).

\medskip
\noindent\textbf{Why error propagation must use the sign-safe criterion $\Phi > 0$ rather than the ratio $D > 1$.} Under uniform relative errors $\pm\varepsilon$ across all five inputs $(R_1, R_2, R_3, Q, E_0)$, the ratio $D = R_2^2/[(R_1 - Q^2/E_0)R_3]$ suffers a spurious pole and sign reversal whenever the opposite perturbation corner $R_1(1-\varepsilon) - Q^2(1+\varepsilon)^2/[E_0(1-\varepsilon)]$ crosses zero. Direct root-finding shows that this denominator sign-flip occurs at \textbf{$\varepsilon_{\mathrm{flip}} = 1.3414\%$ on B1}, \textbf{$5.0041\%$ on B2}, and \textbf{$9.7411\%$ on B3a} ($12.4045\%$ on B3b)---meaning that naively testing $D > 1$ would fail at $\varepsilon = 5.1\%$ on B2 and at $\varepsilon = 9.8\%$ on B3a (both below their true strict-exclusion margins), even though $R_1 < Q^2/E_0$ excludes the passive dielectric class \textit{even more strongly}. Evaluating the \textbf{sign-safe polynomial criterion $\Phi > 0$} (equivalently $\Delta_{\mathrm{norm}} > 0$) across all $2^5 = 32$ sign corners eliminates this singularity completely, because negative $(R_1 - Q^2/E_0)$ makes $\Phi = R_2^2 - (R_1 - Q^2/E_0)R_3$ strictly larger than $R_2^2 > 0$.

\medskip
\noindent\textbf{Three distinct uncertainty-guarantee regimes and an explicit B2 $\pm 5\%$ two-model overlap counterexample.} With the same set of uncertain inputs, excluding overlap of two $\pm\delta$ measurement boxes is strictly more demanding than a one-sided $\pm\varepsilon$ nominal sign test (hence Regime~III is strictly tighter than both Regime~I and Regime~II). Regimes~I and~II need not be universally ordered, because Regime~I perturbs $(Q,E_0)$ whereas Regime~II holds $(Q,E_0)$ exact: setting $b = Q^2/E_0$, $H = 2aR_2$, $X = R_1 + a^2 R_3$, and $t = (1-e)/(1+e)$, the two-probe margins satisfy $G_2 - G_1 = t(1-t)(b - H)$, which flips sign whenever $b > H$ (for instance, on B1 at $a_* = 0.001742$, where $b = 16{,}630.29 > H = 7{,}275.29$, the Regime~II critical threshold $10.0276\%$ exceeds the Regime~I threshold $7.6766\%$). Specifically, if any observable $x_{\mathrm{obs}}$ lies within $\pm\delta$ of both $x^S$ and $x^D$, then $[(1-\delta)/(1+\delta)]x^S \le x^D \le [(1+\delta)/(1-\delta)]x^S$. We therefore distinguish three exact regimes (Table~\ref{tab:uncertainty6b}):
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Regime I (One-sided nominal perturbation, $\varepsilon_1$):} Perturbing only the scalar observables by $\pm\varepsilon_1$ still yields $\Phi > 0$ (or $\Psi_a > 0$), ruling out an unperturbed dielectric matching the perturbed scalar data.
  \item \textbf{Regime II (Two-model readout overlap with exact $Q$ and $E_0$, $\delta_2$):} Both the scalar field and the competing dielectric share the exact same $(Q,E_0)$, while \textbf{both} models' multipole readouts carry $\pm\delta_2$ relative measurement uncertainty. No overlap exists iff $(R_2[(1-\delta)/(1+\delta)])^2 > (R_1[(1+\delta)/(1-\delta)] - Q^2/E_0)R_3[(1+\delta)/(1-\delta)]$ (three-probe) or $2a R_2(1-\delta)/(1+\delta) > R_{\mathrm{mix}}(a)(1+\delta)/(1-\delta) - Q^2/E_0$ (two-probe; maximized over $a > 0$ at $a_{\mathrm{wc}}^{(2)} = (R_2/R_3)[(1-\delta)/(1+\delta)]^2$, matching the exact three-probe $\delta_2$).
  \item \textbf{Regime III (Full two-model overlap with all inputs uncertain on both models, $\delta_3$):} Every input---$(Q,E_0)$ as well as all multipole readouts---carries $\pm\delta_3$ relative uncertainty on both models. Because the two-model overlap factor $[(1-\delta_3)/(1+\delta_3)]^2$ enters identically to the one-sided factor $(1-\varepsilon_1)/(1+\varepsilon_1)$ across every term of both $\Phi$ and $\Psi_a$, Regime~III obeys the \textbf{exact closed-form algebraic bridge}:
  \begin{equation}
    \delta_3^* = \frac{\varepsilon_1^*}{1 + \sqrt{1 - (\varepsilon_1^*)^2}} \approx \frac{\varepsilon_1^*}{2},
  \end{equation}
  verified across every benchmark and both three-probe and two-probe protocols.
\end{enumerate}

\noindent\textbf{Explicit B2 $\pm 5\%$ two-model overlap counterexample (shared preset $a = 0.00962$).} Although the shared preset $a = 0.00962$ certifies a $\pm 6.50\%$ one-sided nominal guarantee across all four benchmarks, its Regime~II two-model readout guarantee on \textbf{B2} is only \textbf{$\pm 4.6612\%$}. Consequently, at $\pm 5\%$ readout error with \textbf{exact identical} $Q = 9826.3323$ and $E_0 = 6459.4749$, a legal single thin-shell dielectric placed at the AM--GM equality radius $r_0 = 1/\sqrt{a} = 10.1956$ with $M_{\mathrm{free}} = E_0$, $R_2^D = 0.91\,R_2^S \approx 2{,}059{,}105.5$, and $m_0 = a R_2^D \approx 19{,}808.59$ has true responses $(R_{\mathrm{mix}}^D = 54{,}565.28,\, R_2^D = 2{,}059{,}105.5)$, while \textbf{B2} has true responses $(R_{\mathrm{mix}}^S = 49{,}741.82,\, R_2^S = 2{,}262{,}753.3)$. Both models share the identical observed readout $(R_{\mathrm{mix}}^{\mathrm{obs}} = 51{,}924.65,\, R_2^{\mathrm{obs}} = 0.952\,R_2^S \approx 2{,}154{,}141.1)$ within relative errors $(+4.388\%, -4.800\%)$ of B2 and $(-4.839\%, +4.615\%)$ of the thin shell---all four strictly inside $\pm 5\%$---demonstrating directly why two-model indistinguishability requires the tighter Regime~II ($\pm 4.66\%$) and Regime~III ($\pm 3.25\%$) bounds on B2 summarized in Table~\ref{tab:uncertainty6b}.

\begin{table}[htbp]
\centering
\renewcommand{\thetable}{6A}
\renewcommand{\theHtable}{6A}
\caption{Instantaneous Multipole Realizability Diagnostics (Passive Local Class $\Leftrightarrow \Phi \le 0,\, \Delta_{\mathrm{norm}} \le 0$) and Finite-Pulse Scalar Reference.}
\label{tab:multipole6a}
\scriptsize
\setlength{\tabcolsep}{3.2pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\textwidth}{@{}L{3.55cm}rrrrrY@{}}
\toprule
\textbf{Test Case / Protocol} & $\bm{R_1}$ & $\bm{R_2}$ & $\bm{R_3}$ & $\bm{D}$ & $\bm{\Delta_{\mathrm{norm}}}$ & \textbf{Regime / Reference Note} \\
\midrule
\textbf{B1 static ($\beta=0$, $N=1280$)} & 17,547.02 & 2,088,200.5 & 302,113,968.9 & \textbf{15.74465} & \textbf{+0.93649} & Excluded ($\Phi>0$; ungauged control) \\
\textbf{B2 static ($N=1280$/BVP)} & 18,263.72 & 2,262,753.3 & 340,140,572.4 & \textbf{4.53994} & \textbf{+0.77973} & Excluded ($\Phi>0$) \\
\textbf{B3a static ($N=1280$/BVP)} & 9,131.25 & 733,010.7 & 72,168,765.4 & \textbf{2.52006} & \textbf{+0.60318} & Excluded ($\Phi>0$) \\
\textbf{B3b static ($N=1280$/BVP)} & 3,782.17 & 175,333.3 & 10,256,403.9 & \textbf{2.01799} & \textbf{+0.50446} & Excluded ($\Phi>0$) \\
\textbf{B3b PDE ($h=0.40$, $\tau=0$)} & 3,774.33 & 174,464.2 & 10,206,675.6 & \textbf{2.01998} & \textbf{+0.50495} & Instant.\ ($+0.099\%$ vs.\ static, grid $Q_h$) \\
\textbf{B3b PDE ($h=0.25$, $\tau=0$)} & 3,779.10 & 174,992.7 & 10,236,915.7 & \textbf{2.01876} & \textbf{+0.50465} & Instant.\ ($+0.038\%$ $Q_h$; $2.01816$ cont.\ $Q$) \\
\midrule
B3b PDE ($h=0.35$, $\tau=0.0$) & 3,776.16 & 174,667.0 & 10,218,283.3 & 2.01951 & $+0.50483$ & Instantaneous reference at $h=0.35$ \\
B3b PDE ($h=0.35$, $\tau=0.6$) & 3,740.04 & 171,548.6 & 9,931,989.7  & 2.05438 & $+0.51324$ & Finite-$\tau$ rate only (Thm.~\ref{thm:multipole} N/A; Sec.~\ref{sec:finite_tau}) \\
B3b PDE ($h=0.35$, $\tau=1.8$) & 3,559.73 & 156,887.7 & 8,585,220.9  & 2.27180 & $+0.55982$ & Finite-$\tau$ rate only (Thm.~\ref{thm:multipole} N/A; Sec.~\ref{sec:finite_tau}) \\
B3b PDE ($h=0.35$, $\tau=4.0$) & 3,232.26 & 135,811.0 & 6,906,454.5  & 2.85776 & $+0.65008$ & Finite-$\tau$ rate only (Thm.~\ref{thm:multipole} N/A; Sec.~\ref{sec:finite_tau}) \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering
\renewcommand{\thetable}{6B}
\renewcommand{\theHtable}{6B}
\caption{Conservative Four-Decimal Uncertainty Guarantees Across All Three Error Regimes (3-Probe Pure-Order $\Phi$ vs.\ 2-Probe Mixed $\Psi_a$).}
\label{tab:uncertainty6b}
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\textwidth}{@{}Yccc@{}}
\toprule
\textbf{Benchmark / Protocol} &
\makecell{\textbf{Regime I: One-Sided}\\\textbf{Nominal ($\bm{\varepsilon_1}$)}} &
\makecell{\textbf{Regime II: Two-Model Readouts}\\\textbf{Only, Exact $(Q,E_0)$ ($\bm{\delta_2}$)}} &
\makecell{\textbf{Regime III: Two-Model}\\\textbf{All Inputs ($\bm{\delta_3}$)}} \\
\midrule
\textbf{3-Probe Pure-Order $\Phi$ (scale-free) --- B1}  & \textbf{$\pm 14.1827\%$} & \textbf{$\pm 13.4944\%$} & \textbf{$\pm 7.1274\%$} \\
\textbf{3-Probe Pure-Order $\Phi$ (scale-free) --- B2}  & \textbf{$\pm 12.3444\%$} & \textbf{$\pm 10.9238\%$} & \textbf{$\pm 6.1959\%$} \\
\textbf{3-Probe Pure-Order $\Phi$ (scale-free) --- B3a} & \textbf{$\pm 9.9664\%$}  & \textbf{$\pm 8.1212\%$}  & \textbf{$\pm 4.9956\%$} \\
\textbf{3-Probe Pure-Order $\Phi$ (scale-free) --- B3b} & \textbf{$\pm 8.3880\%$}  & \textbf{$\pm 6.5818\%$}  & \textbf{$\pm 4.2014\%$} \\
\midrule
2-Probe Optimal $\Psi$ ($a_{\mathrm{wc}}$)* --- B1 ($0.005195$)  & $\pm 14.1827\%$ & $\pm 12.9543\%$ ($13.4944\%$ at $a=0.004016$) & $\pm 7.1274\%$ \\
2-Probe Optimal $\Psi$ ($a_{\mathrm{wc}}$)* --- B2 ($0.005191$)  & $\pm 12.3444\%$ & $\pm 10.6030\%$ ($10.9238\%$ at $a=0.004290$) & $\pm 6.1959\%$ \\
2-Probe Optimal $\Psi$ ($a_{\mathrm{wc}}$)* --- B3a ($0.008316$) & $\pm 9.9664\%$  & $\pm 7.9705\%$ ($8.1212\%$ at $a=0.007334$)   & $\pm 4.9956\%$ \\
2-Probe Optimal $\Psi$ ($a_{\mathrm{wc}}$)* --- B3b ($0.014449$) & $\pm 8.3880\%$  & $\pm 6.4917\%$ ($6.5818\%$ at $a=0.013133$)   & $\pm 4.2014\%$ \\
\midrule
2-Probe Shared Preset ($a=0.00962$) --- B1  & $\pm 8.6757\%$ & $\pm 6.5400\%$ & $\pm 4.3460\%$ \\
2-Probe Shared Preset ($a=0.00962$) --- B2  & $\pm 6.5007\%$ & $\pm 4.6612\%$ & $\pm 3.2538\%$ \\
2-Probe Shared Preset ($a=0.00962$) --- B3a & $\pm 9.6612\%$ & $\pm 7.3994\%$ & $\pm 4.8419\%$ \\
2-Probe Shared Preset ($a=0.00962$) --- B3b & $\pm 6.5049\%$ & $\pm 5.7187\%$ & $\pm 3.2559\%$ \\
\textbf{Shared Preset ($a=0.00962$) --- Common 4-Benchmark} & \textbf{$\pm 6.50\%$} & \textbf{$\pm 4.66\%$} & \textbf{$\pm 3.25\%$} \\
\bottomrule
\end{tabularx}
\par\vspace{3pt}
\begin{minipage}{\textwidth}
\scriptsize\textit{*Note: All printed percentages are rounded strictly downward to four decimal places so that strict exclusion holds throughout the stated interval. Under Regime~II, optimizing $a$ specifically for exact $(Q,E_0)$ at $a_{\mathrm{wc}}^{(2)} = (R_2/R_3)[(1-\delta_2^*)/(1+\delta_2^*)]^2$ recovers the exact 3-probe $\delta_2$ values listed in parentheses. The shared-preset guarantees assume exact calibration of the mixing coefficient $a$ itself and do not include parameter-drift error on $a$ (e.g., at $a = 0.009621$, the B2 Regime~I and~II margins at $\pm 6.50\%$ and $\pm 4.66\%$ turn negative).}
\end{minipage}
\end{table}

\subsection{Finite-Pulse-Width Counterexamples and Convergent Wavenumber Sweep}
\label{sec:finite_tau}

\noindent\textbf{Why the post-pulse rate criterion $\Phi \le 0$ breaks down at finite pulse width $\tau > 0$ whenever the effective velocity response kernel changes sign.} Under the smooth \textit{nonnegative} normalized raised-cosine pulse $f(t) = [1 - \cos(2\pi t/\tau)]/\tau \ge 0$ on $0 < t < \tau$, an initially quiescent passive lossless harmonic oscillator $\ddot{q} + \omega^2 q = f(t)$ acquires an exact end-of-pulse velocity proportional to:
\begin{equation}
  F(x) = \int_0^1 [1 - \cos(2\pi s)]\cos[x(1-s)]\,\dd s = \frac{4\pi^2 \sin x}{x(4\pi^2 - x^2)}, \qquad x = \omega\tau.
\end{equation}
Although $f(t) \ge 0$ everywhere, its velocity response kernel $F(x)$ changes sign---for example, $F(\pi/2) = 32/(15\pi) > 0$ whereas $F(2\pi) = -1/2 < 0$ (by continuous limit)---so the effective post-pulse radial weight ceases to be non-negative at finite $\tau > 0$ even when oscillator strengths and stored energies are strictly positive. Specifically, setting $M_{\mathrm{free}} = E_0$ and placing two thin shells of local passive oscillators at $r^2 = 1$ and $r^2 = 2$ with positive strengths $15\pi/32$ and $2/5$ and frequencies satisfying $\omega\tau = \pi/2$ and $2\pi$ across all three probes yields effective continuous end-of-pulse weights $+1$ and $-1/5$, hence:
\begin{equation}
  \left(R_1 - \frac{Q^2}{E_0},\, R_2,\, R_3\right) = \left(\frac{4}{5},\,\frac{3}{5},\,\frac{1}{5}\right), \qquad
  D = \frac{(3/5)^2}{(4/5)(1/5)} = \frac{9}{4} = 2.25 > 1, \qquad
  \Delta_{\mathrm{norm}} = +\frac{5}{9} > 0
\end{equation}
(and $D \approx 2.35281$ under 114-step discrete midpoint driving at $\tau=4$, $\Delta t=0.035$ with exact oscillator propagation, post-pulse displacement difference quotient over $[4.025, 4.060]$, and normalization by the discrete pulse-weight sum $\sum_j w_j = 1.000000212$---or $2.35135$ when subtracting unnormalized $b = Q^2/E_0$ using B3b's grid calibration $b \approx 2297.74103$---whereas reading the instantaneous end-of-pulse velocity directly at $t=4$ remains $\approx 2.25$; slightly broadening the shells or adding small damping preserves $\Phi > 0$). Consequently, Theorem~\ref{thm:multipole} is strictly an instantaneous ($\tau \to 0^+$) realizability theorem and does not carry over universally to finite-$\tau$ rate readouts.

\medskip
\noindent\textbf{Linear-ramp endpoint guarantee vs.\ delayed difference-quotient breakdown ($D = 1 \to 2.25$), and exact pulse-work normalization.} Whether a finite-$\tau$ rate protocol preserves $\Phi \le 0$ depends jointly on the pulse shape \textit{and} the readout operator. Under continuous driving by a unit-area truncated linear ramp $f(t) = 2t/\tau^2$ on $(0,\tau)$, the exact end-of-pulse velocity kernel at $t=\tau^+$ is $A(x) = \int_0^1 2s\cos[x(1-s)]\,\dd s = 2(1-\cos x)/x^2 = \operatorname{sinc}^2(x/2) \ge 0$ for all $x = \omega\tau$, which \textit{does} preserve $\Phi \le 0$ on lossless linear passive oscillators for arbitrary $\tau > 0$ \textbf{strictly when driven continuously and read out by instantaneous velocity at $t=\tau^+$}. If, however, the post-pulse readout is evaluated as a delayed displacement difference quotient over $[t_0, t_0+h]$ ($d = t_0 + h/2 - \tau > 0$), free post-pulse oscillation turns the effective kernel into $H(\omega) = \operatorname{sinc}(\omega h/2)[A(\omega\tau)\cos(\omega d) - B(\omega\tau)\sin(\omega d)]$, where $B(x) = \int_0^1 2s\sin[x(1-s)]\,\dd s = 2(x-\sin x)/x^2$, which again changes sign. For example, at $\tau = 4$, $t_0 = 4.025$, $h = 0.035$ ($d = 0.0425$), placing two lossless passive shells at $r^2 = 1$ and $r^2 = 2$ with $x = \omega\tau \in \{\pi/2, 2\pi\}$ gives $H = (0.80272879, -0.02123155)$; choosing fixed positive oscillator strengths $(1/H_1, -0.2/H_2) \approx (1.24575076, 9.41994562)$ with $M_{\mathrm{free}} = E_0$, the \textbf{exact same passive medium} under the \textbf{exact same linear-ramp pulse} yields \textbf{$D = 1$} ($\Phi = 0$, realizable) under exact continuous end-of-pulse velocity readout at $t=4^+$ (where $A(2\pi)=0$), yet yields \textbf{$D = 9/4 = 2.25 > 1$} ($\Delta_{\mathrm{norm}} = +5/9 > 0$) under the $[4.025, 4.060]$ post-pulse difference quotient (and the two-shell effective kernels remain opposite in sign under discrete midpoint driving as well). Any delayed, finite-difference, or time-discrete rate protocol must therefore be checked against its actual effective kernel rather than assuming the continuous endpoint kernel.

A waveform-independent candidate route on \textbf{lossless linear passive oscillators} is replacing post-pulse rates with \textbf{properly normalized total pulse work}. Under a unit-area pulse ($\int_0^\tau f(t)\,\dd t = 1$) driving $\Phi_{\mathrm{ext}}^{(L)} = -(\kappa_L/L)r^L P_L(\cos\theta) f(t)$, the total energy $W_L$ delivered to a rigid carrier plus local lossless linear oscillators satisfies:
\begin{equation}
  \widetilde{R}_L \equiv \frac{2L\, W_L}{\kappa_L^2} = \mathbf{1}_{L=1}\frac{Q^2}{M_{\mathrm{free}}} + \int r^{2L-2}\,|\widehat{f}(\omega)|^2\,\dd\mu(r,\omega) \qquad (L=1,2,3),
\end{equation}
where $\widehat{f}(\omega) = \int_0^\tau f(t)e^{i\omega t}\,\dd t$ (if $\int_0^\tau f(t)\,\dd t \neq 1$, divide further by $|\int_0^\tau f(t)\,\dd t|^2$; zero-area pulses cannot subtract $Q^2/E_0$). Because $|\widehat{f}(\omega)|^2 \ge 0$ everywhere, the normalized triple $(\widetilde{R}_1, \widetilde{R}_2, \widetilde{R}_3)$ shares a non-negative radial measure across $L=1,2,3$ and obeys $\Phi(\widetilde{R}_1, \widetilde{R}_2, \widetilde{R}_3, Q, E_0) \le 0$ for arbitrary pulse shapes and durations $\tau > 0$. The $2L$ factor is essential: for $Q^2/E_0 = 1$, $M_{\mathrm{free}} = E_0$, and a single shell at $r=1$ with unit effective spectral weight, the properly normalized triple $(2,1,1)$ satisfies $\Phi = 0$, whereas substituting raw $W_L/\kappa_L^2 = (1, 1/4, 1/6)$ directly into $\Phi$ falsely yields $\Phi = 1/16 > 0$. Extending this lossless linear-oscillator work bound to general dissipative passive media or live PDE/experimental implementations (alongside time-domain positive-real sum rules Nordebo and \v{S}tumpf~\cite{Nordebo2024}, frequency-domain susceptibility bounds, or short-pulse extrapolations) remains an open direction. Furthermore, spatially nonlocal positive-semidefinite kernels and deformable charged continua lie outside the rigid-carrier + local-measure class of Theorem~\ref{thm:multipole}, so $\Phi > 0$ excludes that specified dielectric class without uniquely identifying a complex scalar field.

\medskip
\noindent\textbf{Simultaneous 9-readout finite-pulse fit by one fixed passive medium.} Under the nonnegative raised-cosine pulse (whose effective post-pulse velocity kernel changes sign) and post-pulse difference-quotient readout, even requiring a single passive lossless dielectric model to share \textit{one fixed parameter set} across all three finite pulse durations $\tau \in \{0.6, 1.8, 4.0\}$ and all three multipole orders $L \in \{1, 2, 3\}$ in Table~\ref{tab:multipole6a} still fails to exclude the passive oscillator class. Setting $M_{\mathrm{free}} = E_0$, placing three thin shells at $r = (3, 7, 12)$, and assigning four shared oscillator frequencies $\omega = (0.5, 1.5, 3.0, 8.5)$ under the archived midpoint discretization ($\Delta t = 0.035$, first post-pulse displacement difference quotient), the $3\times 4$ response matrix $F(\tau,\omega) = \operatorname{sinc}(\omega\Delta t/2)\sum_j w_j \cos[\omega(t_0 + \Delta t/2 - t_j)]$ ($\det F[:, :3] = -0.807964$) admits a strictly positive null vector (printed to 6 decimal places as $(0.123982, 0.121404, 0.224056, 0.530558)$; substituting this rounded display vector gives residual $3.65\times 10^{-7}$, whereas the fit below uses the unrounded double-precision SVD null vector). Shifting each shell's linear solution along this double-precision positive null vector yields 12 strictly positive oscillator strengths (minimum $12.1404$) that simultaneously match all nine \textbf{unrounded archived} finite-$\tau$ rates (Table~\ref{tab:archive}) to linear-algebra machine precision (\textbf{$6.66\times 10^{-15}$--$8.94\times 10^{-15}$} across independent linear solvers, reported as $\sim 10^{-14}$; this reflects exact linear algebraic matching rather than PDE or experimental accuracy). Evaluated directly against the printed rounded entries of Table~\ref{tab:multipole6a} ($R_1$ to two decimals, $R_2$ and $R_3$ to one decimal), those same strengths differ by \textbf{$1.16\times 10^{-6}$} solely from table rounding, while refitting directly to the printed rounded Table~\ref{tab:multipole6a} entries likewise reaches machine precision (\textbf{$6.00\times 10^{-15}$}) with oscillator strengths shifted by approximately $0.02203$ ($0.02203007$). Separate positive-strength fits also exist under left-endpoint driving and ideal continuous end-of-pulse velocity readouts, but parameter sets are \textbf{not} interchangeable across timing conventions: keeping the midpoint pulse weights while shifting the application timestamps earlier by $\Delta t/2$ incurs a $19.19\%$ error ($19.1944\%$), while switching both pulse sampling and application times to left-endpoints incurs a $0.1245\%$ error. In the continuum instantaneous limit $\tau\to 0^+$ (evaluated from the continuum moment sums rather than discrete midpoint stepping where $\tau < 0.0175$ triggers no midpoints at $\Delta t = 0.035$), this fitted medium gives $R_1 \approx 44{,}966.08$ and $D \approx 0.60476 \le 1$---starkly distinct from B3b ($R_1 = 3{,}776.16$, $D = 2.01951$ at $h=0.35$)---and this instantaneous value is not uniquely fixed by the nine finite-$\tau$ rates (increasing the positive null-vector shift from $100$ to $500$ lowers instantaneous $D$ from $0.60476$ to $0.56977$ without altering the nine finite-$\tau$ rates). Although this construction fits only the nine discrete post-pulse rates---not full time waveforms, normalized pulse work, or arbitrary durations, and without claiming physical fabricability---it confirms that whenever the effective velocity response kernel changes sign under unrestricted oscillator spectra, rate-based exclusion requires the instantaneous $\tau\to 0^+$ limit, a strictly non-negative effective readout kernel, or properly normalized total pulse work.

Finally, Table~\ref{tab:ksweep6c} verifies the instantaneous vacuum Laplace electrode probe $\Phi_{\mathrm{ext}}^{(k)} = -(\kappa/k) I_0(k r_\perp)\sin(k z)$ across wavenumbers $k \in [0.04, 0.20]$ inside the sufficient convergence region $k < \lambda = \sqrt{1 - \Omega^2} = 0.2430$ on \textbf{B3b} (even at the endpoint $k = \lambda$, the Coulomb-tail power factor $r^{-1 - \Omega c/\lambda}$ with $c = \beta Q/(4\pi)$ yields an integrable asymptotic radial envelope decaying as $r^{-2\Omega c/\lambda} \approx r^{-25.69}$ on B3b, confirming convergence at $k = \lambda$). Live 2D Maxwell PDE rates match grid-analytic integrals to $0.16\%$--$0.18\%$ across the entire sweep.

\begin{table}[htbp]
\centering
\renewcommand{\thetable}{6C}
\renewcommand{\theHtable}{6C}
\caption{Convergent Vacuum Laplace Wavenumber Sweep on B3b ($k \in [0.04, 0.20] < \sqrt{1-\Omega^2} = 0.2430$, $h=0.35$).}
\label{tab:ksweep6c}
\footnotesize
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}crrr@{}}
\toprule
\textbf{Wavenumber $\bm{k}$} & \textbf{Live 2D Maxwell PDE $\bm{R_k}$} & \textbf{Grid-Analytic Integral $\bm{R_k}$} & \textbf{Relative Difference} \\
\midrule
\textbf{0.04} & 3,778.45 & 3,785.12 & $-0.176\%$ \\
\textbf{0.08} & 3,811.49 & 3,817.89 & $-0.168\%$ \\
\textbf{0.12} & 3,954.49 & 3,960.78 & $-0.159\%$ \\
\textbf{0.16} & 4,343.96 & 4,350.85 & $-0.158\%$ \\
\textbf{0.20} & 5,189.57 & 5,198.60 & $-0.174\%$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Level 4 Exclusion: Isotropic Relativistic Charged Fluids and Discrete Gauge Phase Consistency}
\label{sec:level4}

\subsection{Exact \texorpdfstring{$(2/3)G$}{(2/3)G} Wave-Gradient Inertia Deficit Under Fixed Static Charge Density}
\label{sec:fluid_gap}

Abandoning rigid skeletons, a competitor can deploy a deformable isotropic classical relativistic charged fluid ($T_{\mathrm{fluid}}^{\mu\nu} = (\varepsilon_{\mathrm{fluid}} + p_{\mathrm{fluid}})u^\mu u^\nu - p_{\mathrm{fluid}} g^{\mu\nu}$, $p_r = p_t = p_{\mathrm{fluid}}(r)$) whose local enthalpy density $w(r) = \varepsilon_{\mathrm{fluid}} + p_{\mathrm{fluid}}$ is tuned to match the soliton's instantaneous current response.

\begin{theorem}[Isotropic Relativistic Fluid Energy--Inertia Gap at Fixed $\rho_0(r)$]
\label{thm:fluid}
Consider any static, spherically symmetric isotropic relativistic perfect fluid ($p_r = p_t = p_{\mathrm{fluid}}(r)$, $p_{\mathrm{fluid}}(\infty) = 0$, with no additional supporting stress) coupled to Maxwell electrodynamics at the same gauge coupling $\beta$ that shares (i) the identical static charge density $\rho_0(r) = u(r)^2 v(r)$ and (ii) the identical pointwise instantaneous current kernel $\ve{j}(0^+,\ve{x}) = [\rho_0(r)^2/w(r)]\ve{E}_{\mathrm{impulse}}(\ve{x}) \equiv u(r)^2 \ve{E}_{\mathrm{impulse}}(\ve{x})$. Then the combined fluid-plus-Maxwell system has exact total rest energy and relativistic translational inertia:
\begin{equation}
  E_{\mathrm{tot}}^{(\mathrm{iso\ fluid + EM})} = M_{\mathrm{eff}}^{(\mathrm{iso\ fluid + EM})} = 2T + \frac{4}{3}C = E_0 - \frac{2}{3}G < E_0,
\end{equation}
leaving an unclosable deficit equal to the scalar wave-gradient inertia $(2/3)G > 0$.
\end{theorem}

\begin{proof}
Pointwise current matching $\rho_0^2/w = u^2$ locks $w(r) = u(r)^2 v(r)^2$, so $\int w(r)\,\dd^3 x = 2T$. Hydrostatic balance against radial Coulomb repulsion requires $p'_{\mathrm{fluid}}(r) = \rho_0(r)v'(r)$. Integrating by parts in 3D yields $\int p_{\mathrm{fluid}}(r)\,\dd^3 x = -\frac{1}{3}\int r\rho_0(r)v'(r)\,\dd^3 x = -\frac{1}{3\beta}\int r(v'' + 2v'/r)v'\,\dd^3 x = -\frac{1}{3}C$ (verified directly on B3b: $\int r\rho_0 v'\,\dd^3 x = 434.8476 \equiv C$). Thus $\int\varepsilon_{\mathrm{fluid}}\,\dd^3 x = \int(w - p_{\mathrm{fluid}})\,\dd^3 x = 2T + \frac{1}{3}C$. Adding the static Coulomb energy $C$ yields $E_{\mathrm{tot}}^{(\mathrm{iso\ fluid + EM})} = 2T + \frac{4}{3}C$, which equals the von Laue drift mass $\int w\,\dd^3 x + \frac{4}{3}C = 2T + \frac{4}{3}C$. Comparing with the Derrick partition $E_0 = 2T + \frac{2}{3}G + \frac{4}{3}C$ leaves the exact deficit $(2/3)G$.
\end{proof}

On \textbf{B3b}, $2T + (4/3)C = 1671.4919$ ($93.90\%$ of $E_0 = 1780.0211$), leaving an unclosable $6.10\%$ rest-energy and inertial deficit equal to $(2/3)G = \mathbf{108.5292}$ arising from the wave amplitude's radial-tangential stress anisotropy $p_r - p_t = (u')^2$.

\medskip
\noindent\textbf{Why independent specification of $\rho_0(r)$ is indispensable (rescaling counterexample).} Three integral moments $(R_1, R_2, R_3)$ alone do not determine the pointwise current kernel, and even if the pointwise kernel $\ve{j}(0^+) = u(r)^2 \ve{E}_{\mathrm{impulse}}$ is matched everywhere at the same $\beta$, dropping the constraint of identical static charge density $\rho_0(r)$ allows an isotropic fluid to match $E_0$. Specifically, define the rescaled charge profile $\rho_a(r) = a^3 \rho_0(ar)$ ($a \ge 1$) with enthalpy $w_a(r) = \rho_a(r)^2/u(r)^2$, hydrostatic pressure $p_a$ from $p'_a = \rho_a E_a$ ($p_a(\infty) = 0$), and $\varepsilon_a = w_a - p_a$. For every $a \ge 1$, total charge $Q$ and the pointwise current kernel $\rho_a^2/w_a \equiv u^2$ remain unchanged, while the Coulomb energy scales as $aC$. Total energy $\int w_a\,\dd^3 x + \frac{4}{3}aC$ starts at $2T + \frac{4}{3}C < E_0$ at $a=1$ and grows without bound as $a \to \infty$, crossing $E_0$ at some intermediate $a^* > 1$ (this static, pointwise zero-field-derivative construction does not establish dynamical stability, a causal equation of state, or global linearized perturbation regularity in the exponential tail where $u^2/\rho_a$ diverges, but proves that Theorem~\ref{thm:fluid} requires independent knowledge of $\rho_0(r)$).

\subsection{Discrete Gauge Phase--Flux Consistency Check and Kinematic Equivalence Boundary}
\label{sec:phase_flux}

In a minimally coupled complex wave field $\psi = u\exp(i\theta)$, the gauge-invariant phase velocity $\ve{k} = \nabla\theta - \ve{A}$ obeys the exact kinematic identity $\nabla\times\ve{k} + \ve{B} \equiv 0$ on every node-free ($u > 0$) simply connected region. In our 2D Peierls--Yee evolutions on B3b ($T = 24.01$ across 686 steps at $\Delta t = 0.035$, $h = 0.35$), evaluating the discrete link phase angle $\arg(\psi_i^* \exp(-ih A_{ij})\psi_j)/h$ around each plaquette in the core region (four-corner average amplitude $>0.25$) and comparing against plaquette flux $B_\phi$ confirms machine-precision discrete gauge-phase consistency:
\begin{itemize}[leftmargin=1.4em,itemsep=2pt]
  \item \textbf{$L=1$ dipole impulse:} core peak $|B_\phi| = 1.4747\times 10^{-3}$, $\max|\operatorname{curl}(\ve{k}_{\mathrm{link}}) + B_\phi| = 3.77\times 10^{-15}$, relative residual \textbf{$2.56\times 10^{-12}$};
  \item \textbf{$L=2$ quadrupole impulse:} core peak $|B_\phi| = 1.5031\times 10^{-4}$, $\max|\operatorname{curl}(\ve{k}_{\mathrm{link}}) + B_\phi| = 3.16\times 10^{-15}$, relative residual \textbf{$2.10\times 10^{-11}$}.
\end{itemize}
Two methodological boundaries must be stated clearly: (i) because the Peierls evolution current uses $\operatorname{Im}(\psi_i^*\exp(-ih A_{ij})\psi_j)/h$ (proportional to $\sin(\arg)/h$ after amplitude division) whereas the plaquette diagnostic uses $\arg(\cdot)/h$ on the same link variables that define $B_\phi$, these $10^{-12}$--$10^{-11}$ residuals verify discrete gauge-phase consistency of the solver rather than constituting an independent experimental current measurement; and (ii) vanishing superflow curl $\nabla\times\ve{k} + \ve{B} = 0$ determines the spatial phase $\theta(\ve{x})$ only at the \textbf{kinematic} level on node-free simply connected regions and does not by itself dictate the nonlinear amplitude dynamics of $u(t,\ve{x})$.

\section{Scope Boundaries and Open Constitutive Directions}
\label{sec:boundaries}

To keep every claim strictly within its proven domain, we highlight four explicit scope boundaries:
\begin{enumerate}[leftmargin=1.5em,itemsep=3pt]
  \item \textbf{Complementarity across levels and non-uniqueness of microscopic ontology:} Showing that rigid carriers, electrostatic-Poisson truncations, passive local non-negative dielectrics ($\Phi \le 0$), and fixed-$\rho_0$ isotropic relativistic perfect fluids fail to match the gauged scalar responses does not by itself uniquely deduce a microscopic complex scalar field ontology. In particular, because the ungauged control B1 ($\beta=0$) also violates $\Phi \le 0$ ($D = 15.74465$), Level 3 alone cannot diagnose electrostatic self-screening; between these two stationary scalar classes, Level 1 comoving counter-flow already distinguishes $\beta > 0$ from $\beta = 0$ directly, and combining Level 3 with Level 1 or Level 2 is needed only when simultaneously excluding passive local dielectrics and certifying $\beta > 0$ self-screening (while Level 2 independently excludes $\ve{B}\equiv 0$ truncations). Spatially nonlocal positive-semidefinite polarization kernels, anisotropic deformable continua with tailored shear stresses, and multi-component field models remain outside the excluded classes.

  \item \textbf{Known-$Q$ internal probing vs.\ external charge-history non-uniqueness:} Sections~\ref{sec:level1}--\ref{sec:level4} probe internal constitutive structure under independently known total charge $Q$ and rest energy $E_0$. Inferring an unknown system's net charge or unique interior current solely from external histories is a distinct inverse problem subject to non-uniqueness (Rentzber~\cite{Rentzber2026}).

  \item \textbf{Finite-pulse generalizations (exact endpoint readout vs.\ normalized total pulse work):} Because the effective velocity response kernel can change sign for finite pulse durations $\tau > 0$---both for the nonnegative raised-cosine pulse at $t=\tau^+$ and for the truncated linear ramp $f(t)=2t/\tau^2$ once readout is shifted to a delayed post-pulse difference quotient ($D=1\to 2.25$, Section~\ref{sec:finite_tau})---Theorem~\ref{thm:multipole} does not carry over universally to arbitrary finite-$\tau$ rate readouts (the linear-ramp guarantee holds strictly for continuous driving with exact $t=\tau^+$ velocity readout on lossless linear oscillators). One natural waveform-independent route on lossless linear passive oscillators is replacing post-pulse rates with properly normalized total pulse work $\widetilde{R}_L = 2LW_L/\kappa_L^2$ (for unit-area pulses, carrying non-negative spectral weights $|\int_0^\tau f(t)e^{i\omega t}\,\dd t|^2 \ge 0$), without claiming this extends automatically to general dissipative media or excludes other finite-pulse formulations (time-domain positive-real sum rules Nordebo and \v{S}tumpf~\cite{Nordebo2024}, frequency-domain susceptibility bounds, or short-pulse extrapolations); deriving and testing finite-pulse invariants in live PDEs and dissipative media remains an open next step.

  \item \textbf{Conservative continuum scope and dimensionless units:} All results in this manuscript pertain to the conservative classical continuum KGM system in natural dimensionless units ($c=1$, $m=1$) without claiming uncalibrated SI physical values. Extending the continuum dynamics to fully four-dimensionally covariant charge-conserving dissipation (incorporating covariant charge-density corrections $\Delta\rho$ alongside dissipative spatial currents) and connecting effective continuum models to microscopic discrete or non-unitary substrates are left for dedicated future work.
\end{enumerate}

\section{Conclusions and Audited Reproducibility Data Ledger}
\label{sec:conclusions}

We have established a four-level constitutive diagnostic hierarchy for spherically symmetric nodeless stationary $U(1)$-gauged scalar wave fields interrogated by weak electromagnetic impulses:
\begin{enumerate}[leftmargin=1.5em,itemsep=3pt]
  \item Unconditional Chebyshev covariance internal counter-flow ($\dd H_+/\dd t(0^+)/\kappa > 0$, $\dd M_{1,\alpha}/\dd t(0^+)/\kappa < 0$) without amplitude monotonicity, diagnosing electrostatic self-screening ($\beta > 0$) and verified to $0.0033\%$--$0.1297\%$ $O(h^2)$ accuracy in mirror-free full-Maxwell simulations on B3b while nulling the ungauged control B1;
  \item The strictly positive rotational-vorticity inertia deficit $\Delta_{\mathrm{curl}} > 0$ of electrostatic-Poisson truncations ($M_{\mathrm{Poisson}}^{\mathrm{exact}}/E_0 = 0.6706$ on B3b), contrasted with non-circular full-Maxwell momentum partitioning on B3b, multi-radius finite-sphere net electromagnetic flux, and explicit accounting of the $-49.30$ finite-sphere Maxwell boundary tension;
  \item The sharp necessary-and-sufficient instantaneous three-multipole realizability criterion $\Phi \equiv R_2^2 - (R_1 - Q^2/E_0)R_3 \le 0$ (sign-safe $\Delta_{\mathrm{norm}} = \Phi/R_2^2 \le 0$)---combining classical truncated-moment realizability (Curto and Fialkow~\cite{Curto1991}) with independent $(Q,E_0)$ calibration and rigid-translation subtraction---paired with universal pure-order pairwise realizability (Proposition~\ref{prop:pairwise}), a worst-case-optimal two-probe mixed-multipole reduction $\Psi_a > 0$ (Corollary~\ref{cor:mixed}) matching exact three-probe tolerances at target-tuned optima, and an explicit three-regime uncertainty hierarchy separating one-sided nominal robustness $\varepsilon_1$ from two-model measurement-overlap exclusion $\delta_2$ (exact $Q,E_0$) and $\delta_3 = \varepsilon_1/[1 + \sqrt{1 - \varepsilon_1^2}]$ (all inputs uncertain on both models). At the shared exact preset $a = 0.00962$ across all four benchmarks, these three common guarantees are $\pm 6.50\%$, $\pm 4.66\%$, and $\pm 3.25\%$ (illustrated by an explicit B2 $\pm 5\%$ thin-shell overlap counterexample). Although $\Phi > 0$ is state-dependent rather than universal across arbitrary smooth scalar potentials (Section~\ref{sec:level3_theorems} constructs an explicit $C^\infty$ ungauged non-negative potential with $D\approx 0.67656 \le 0.70169 < 0.7017$ and delineates its scope), all four sextic-potential benchmarks violate $\Phi \le 0$ cleanly (ungauged B1: $D = 15.74465$; screened B2/B3a/B3b: $D = 4.53994$, $2.52006$, $2.01799$; live PDE on B3b $D = 2.01876$ at $h=0.25$), demonstrating that Level 3 tests passive local dielectrics without isolating $\beta > 0$ self-screening on its own (Level 1 already separates $\beta > 0$ from $\beta = 0$ directly). Under the nonnegative raised-cosine pulse (whose end-of-pulse velocity response kernel changes sign) with unrestricted oscillator spectra, both a two-shell continuous-endpoint $D = 9/4$ counterexample and a fixed 3-shell $\times$ 4-frequency passive medium fitting all nine unrounded archived finite-$\tau$ Table~\ref{tab:multipole6a} rates to machine precision ($6.66\times 10^{-15}$--$8.94\times 10^{-15}$; $1.16\times 10^{-6}$ vs.\ printed rounded cells) delineate its finite-pulse breakdown; by contrast, on lossless linear passive oscillators, $\Phi\le 0$ is preserved under the truncated linear ramp $f(t)=2t/\tau^2$ strictly for continuous driving with exact $t=\tau^+$ velocity readout (delayed difference quotients reintroduce sign changes, yielding $D=1\to 2.25$ on one fixed medium), or under properly normalized total pulse work $\widetilde{R}_L = 2LW_L/\kappa_L^2$; and
  \item The exact $6.10\%$ wave-gradient inertia deficit $(2/3)G = 108.53$ on B3b separating gauged scalar fields from isotropic classical relativistic perfect fluids sharing the same $\beta$, $\rho_0(r)$, and pointwise instantaneous current kernel, paired with an explicit $\rho_a$ rescaling counterexample and discrete gauge phase--flux consistency checks on B3b.
\end{enumerate}

All stationary profiles, Peierls--Yee full-Maxwell simulation outputs, sub-grid polar quadrature checks, multipole sweeps, multi-radius flux datasets, and the standalone first-principles Python verification script supporting Tables~\ref{tab:benchmarks2a}--\ref{tab:ksweep6c} are packaged in the companion reproducibility archive (\texttt{reproducibility\_archive/}) with byte-level SHA-256 verification (Table~\ref{tab:archive}).

\begin{table}[!htbp]
\centering
\renewcommand{\thetable}{7}
\renewcommand{\theHtable}{7}
\caption{Reproducibility Data Archive and Byte-Level SHA-256 Checksum Ledger (\texttt{reproducibility\_archive/}).}
\label{tab:archive}
\fontsize{6.6}{8.2}\selectfont
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.20}
\begin{tabularx}{\textwidth}{@{}YrL{8.0cm}@{}}
\toprule
\textbf{Dataset / Script Component \& Archive Filename} & \textbf{Size} & \textbf{Verified SHA-256 Checksum} \\
\midrule
Stationary $N=1280$ profile B1 ($\beta=0$) \newline \texttt{profile\_\allowbreak B1\_\allowbreak beta0\_\allowbreak Om056.npz} & 23,773 B & \texttt{9b6037011e2ddfa5d596db4c5a9fcbd1db4f10fa2397969d57fd3b3d617f9230} \\
Stationary $N=1280$ profile B2 ($\beta=0.002021$) \newline \texttt{profile\_\allowbreak B2\_\allowbreak R38\_\allowbreak beta0020211415.npz} & 51,946 B & \texttt{047b3ca5bb638d031701d73435369b24df3221a68036358fcaf7bc8a947caecb} \\
Stationary $N=1280$ profile B3a ($\beta=0.008$) \newline \texttt{profile\_\allowbreak B3a\_\allowbreak beta008\_\allowbreak Q4800.npz} & 52,709 B & \texttt{e664e24c5a5db1b02e273c85756b5e280e3765ef9b1e3057d78519ff6ebe047c} \\
Stationary $N=1280$ profile B3b ($\beta=0.02$) \newline \texttt{profile\_\allowbreak B3b\_\allowbreak beta02\_\allowbreak Q2022.npz} & 53,413 B & \texttt{b5dcec411364ebc4d6979f1afac4f48b733fe9e5d4871a40d0c862eb80d78917} \\
Static benchmarks \& multi-grid angular spectra \newline \texttt{138\_\allowbreak dataset\_\allowbreak static\_\allowbreak spectra\_\allowbreak 20261220T144158Z\_\allowbreak 2acb3b7a.json} & 21,603 B & \texttt{09f29a5c730b69533be33d9c9f2bcd0402ec2712b145152ac839ac4fc183a9db} \\
Short-time \& finite-$\tau$ dual-track PDE dataset \newline \texttt{138\_\allowbreak dataset\_\allowbreak dual\_\allowbreak track\_\allowbreak pde\_\allowbreak 20261220T151120Z\_\allowbreak 4eca2fac.json} & 689,345 B & \texttt{4c85ca7b40bc26e6657891dfcf6a9c829f77a54f0058bce75d6420550c8e0279} \\
B1 null convergence \& B3b $T=24$ trajectory dataset \newline \texttt{138\_\allowbreak dataset\_\allowbreak b1\_\allowbreak null\_\allowbreak b3b\_\allowbreak long\_\allowbreak 20261220T155157Z\_\allowbreak b092979f.json} & 76,950 B & \texttt{f176651107f3a93cf30f5474c117ffdeb24524fb77376e2f5bdd447fd780b5ea} \\
Sub-grid $O(h^2)$, $\Delta_{\mathrm{curl}}$, non-circular budget \& large-box spectra \newline \texttt{138\_\allowbreak dataset\_\allowbreak subgrid\_\allowbreak noncircular\_\allowbreak 20261221T030921Z\_\allowbreak da479c51.json} & 230,623 B & \texttt{4ab3d84e49844b44bdcd907ca7b7792fc783da0c0c558ae5c95c0d6cd9359d81} \\
Multi-probe dielectric confrontation dataset \newline \texttt{138\_\allowbreak dataset\_\allowbreak dielectric\_\allowbreak confrontation\_\allowbreak 20261221T034452Z\_\allowbreak c79639b8.json} & 55,122 B & \texttt{40041d7dce99543f04a74fba8c10934d0c939a8b5cc6b314cb987f36f6c2512f} \\
Core gauge phase--flux consistency dataset \newline \texttt{138\_\allowbreak dataset\_\allowbreak phase\_\allowbreak flux\_\allowbreak plaquette\_\allowbreak 20261221T072256Z\_\allowbreak 0316093f.json} & 1,030,709 B & \texttt{0f71357fcda7357b5baa1456303d58d602af509a406924ceb5e2fb2ee30f28ca} \\
$D$-invariant $h$-budget, finite-$\tau$ reference, safe $k$-sweep \& multi-radius flux \newline \texttt{138\_\allowbreak dataset\_\allowbreak multipole\_\allowbreak multiradius\_\allowbreak 20261221T150207Z\_\allowbreak ed8eaf0d.json} & 571,344 B & \texttt{8e3a74c6da4b1f62f806a67e58ba0f2ff54fc22b8f6baf536633581892aa8d36} \\
Standalone first-principles Python verification suite \newline \texttt{verify\_\allowbreak 138\_\allowbreak all\_\allowbreak claims.py} & 26,570 B & \texttt{9bd930f3bc192b99446dad45e085f72c95abb3b62cbb7630b8e883835e40ee0a} \\
\bottomrule
\end{tabularx}
\end{table}

\clearpage

\section*{Data and Code Availability}
All stationary radial profiles (\texttt{*.npz}), Peierls--Yee full-Maxwell and electrostatic-Poisson simulation datasets (\texttt{*.json}), and the standalone first-principles Python verification script (\texttt{verify\_138\_all\_claims.py}) listed in Table~\ref{tab:archive} (with exact byte sizes and SHA-256 checksums) are included in the companion reproducibility archive accompanying this preprint.

\section*{AI Use Disclosure}
OpenAI Codex and Google Gemini assisted with language editing, code development, and symbolic and numerical checks. The author takes responsibility for the manuscript and its scientific interpretation.

\section*{Funding}
This research received no external funding.

\section*{Competing Interests}
The author declares no competing interests.


\clearpage
\noindent Public preprint and associated materials: \url{https://doi.org/10.5281/zenodo.25679317}.
\end{document}